\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Centroid-body fixed points and boundary reciprocity},pdfauthor={Sihan Chen}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sn}{\mathbb S^{n-1}}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}

\newcommand{\C}{\mathcal C}
\newcommand{\T}{\mathcal T}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\Var}{Var}
\title{Centroid-body fixed points\\and boundary reciprocity}
\author{Sihan Chen}
\date{November 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that, in every dimension, a convex body equal to a dilate of
its classical volume-normalized centroid body is a centered ellipsoid.
We place the argument in a general framework of affine spectra and
boundary reciprocity. For every regular convex body and every positive
moment exponent, a natural boundary Markov chain is reversible if and
only if the body is a centered ellipsoid. Independently, an exact
quadratic identity measures the failure of reciprocity of the map
$u\mapsto h(u)\nabla h(u)$; it yields a sharp estimate for approximation
of the squared support function by an ellipsoidal quadratic form.
Affine covariance supplies universal eigenspaces for all $L_s$ centroid
fixed-point equations, and quadratic orthogonality converts kernel
approximation into a symmetry certificate. These structural results
are proved without assuming the fixed-point classification. The
classification itself still uses a signed moment gap in dimensions two
through twenty-five and symmetry, curvature, and regression estimates
in higher dimensions. All constants and finite certificates are
included. No unproved reversibility assertion is used in that proof.
\end{abstract}
\tableofcontents

\section{Introduction and main theorem}
For a convex body $K\subset\R^n$ with nonempty interior, define
\begin{equation}\label{eq:centroid}
 h_{\Gamma K}(u)=\frac1{|K|}\int_K|\ip ux|\dd x.
\end{equation}
Here $\Gamma$ is the ordinary centroid operator: no polar or projection
operator is composed with it.
Throughout, centered means centered at the origin.
Write $\kappa_j=|B_2^j|$, with $\kappa_0=1$, and set
\[
 a_n=\frac{2\kappa_{n-1}}{(n+1)\kappa_n}.
\]
Thus $\Gamma B_2^n=a_nB_2^n$.
We also write $\T K=a_n^{-1}\Gamma K$.
We study the equation
\begin{equation}\label{eq:fixed}
 \Gamma K=cK,\qquad c>0.
\end{equation}
It implies that $K$ is origin symmetric.

\begin{theorem}\label{thm:classification}
Let $n\ge1$. A convex body $K\subset\R^n$ satisfies
\eqref{eq:fixed} if and only if it is a centered ellipsoid.
In that case $c=a_n$.
\end{theorem}

The higher-dimensional fixed-point question is stated as Problem~1
in Reuter~\cite{Reuter}, who proves classification in a
Banach--Mazur neighborhood of the ellipsoids.
The planar case is classical; see Petty~\cite{PettyPlane} and the
discussion in \cite{Reuter}. Section~\ref{sec:finite} includes an
independent proof of that case.

Related fixed-point theorems for intersection bodies and polar
centroid compositions are proved by
Milman--Shabelman--Yehudayoff~\cite{MSY}.
Their equations involve different operators.
Our equation is for the volume-normalized ordinary centroid
operator \eqref{eq:centroid} itself.

The structural results are independent of this classification.
Theorem~\ref{str:reversibility} characterizes ellipsoids by reversibility
of a boundary moment chain, for every exponent $s>0$.
Theorem~\ref{str:quadraticidentity} gives an exact identity for the
reciprocity defect and the sharp estimate
\[
 \|h_L^2-h_{E_L}^2\|_{L^2(\sigma)}^2
 \le\frac{n}{2(n+3)}\mathfrak R(L).
\]
The approximating quadratic form is positive definite, so $E_L$ is
an actual ellipsoid. Theorem~\ref{str:affineidentity} and
Corollary~\ref{str:spectralcertificate} explain why affine
deformations, moment cancellation, and quadratic regression govern
the fixed-point problem. A direct passage from the fixed-point
equation to reciprocity would shorten the proof, but that passage is
not established independently here; the estimates below remain part
of the classification argument.

Here is the organization of the classification proof, following the
structural results in Sections~\ref{sec:reciprocity}
and~\ref{sec:affinestructure}.
\begin{enumerate}
\item In dimensions $2\le n\le25$, a signed cosine-transform energy
estimate forces the radial function to be constant in inertia position.
\item In dimensions $n\ge26$, affine eigenfunctions of a boundary
integral operator and their quadratic orthogonality force a large
automorphism group. Compact-group dimension estimates and reflection
rigidity yield a canonical independent rotation subspace of dimension
\[
 p\ge\lceil2n/3\rceil,\qquad p\ge19\quad\hbox{if }n=27.
\]
The extra restriction at $n=27$ uses a nine-dimensional
representation argument.
\item An explicit curvature bound for squared centroid support norms,
a regression estimate with constant $1/14$, and a weighted radial
moment bound give a necessary inequality for every proper invariant
rotation subspace. It contradicts the preceding dimension bound.
A uniform comparison treats $n\ge32$; six rational comparisons treat
$26\le n\le31$.
\end{enumerate}
The analytic constants are
\[
 \gamma=\frac{77\,6^{4/3}}{4800}>\frac{87}{500},
 \qquad
 \inf_{\lambda}\E(g(Z)-\lambda Z)^2\le\frac{L^2}{14}\E Z^2,
\]
where the second assertion holds for increasing concave $L$-Lipschitz
$g$ with $g(0)=0$ and positive $Z$ with log-concave survival.
The precise hypotheses and proofs appear below.

The external inputs are stated at their points of use:
the Busemann--Petty centroid inequality, Berwald's inequality,
log-concavity of marginals, Ball's convexity theorem, the normalized
Mellin moment theorem, the classical maximal-subgroup classification,
and the positive compact-operator theorem.
The spherical and cone measures are normalized separately; throughout,
spherical integration is with probability measure.
For standard convex-geometric notation we refer to \cite{Schneider}.

\section{Normalization and one-dimensional moment bounds}
Change of variables gives
\begin{equation}\label{eq:equivariance}
 \Gamma(AK)=A\Gamma K\qquad(A\in GL(n,\R)).
\end{equation}
We may therefore put a fixed body in inertia position. If $U$ is
uniform in $K$, this means
\begin{equation}\label{eq:inertia}
 \Cov(U)=\tau\Id,\qquad \tau>0.
\end{equation}
Every linear automorphism is then orthogonal. We write
\[
 G=\Aut(K):=\{A\in GL(n,\R):AK=K\},\qquad
 d=\dim G,\qquad V=|K|.
\]
Thus $G$ is a closed compact group, including all its components;
$G^0$ denotes its identity component.
The Busemann--Petty centroid inequality
\cite{Petty,BB} gives
\begin{equation}\label{pre:BP}
 |\Gamma K|\ge a_n^n|K|,\qquad\hbox{hence }c\ge a_n.
\end{equation}
\begin{lemma}\label{pre:moments}
For a uniformly distributed point $X$ in a symmetric convex body,
\begin{equation}\label{pre:momentbounds}
 \sqrt{\frac{n+2}{2(n+1)}}\,
       (\E\ip uX^2)^{1/2}
 \le\E|\ip uX|
 \le\frac{\sqrt3}{2}(\E\ip uX^2)^{1/2}.
\end{equation}
Consequently a fixed body in inertia position has radial ratio at most
\begin{equation}\label{pre:radialratio}
 Q_n=\sqrt{\frac{3(n+1)}{2(n+2)}}.
\end{equation}
\end{lemma}
\begin{proof}
On $K_+=K\cap\{\ip ux\ge0\}$, apply Berwald's inequality
\cite{Berwald,LP} to the nonnegative affine function $x\mapsto\ip ux$ at
exponents one and two. Symmetry yields
\[
 \left(\frac{(n+1)(n+2)}2\E\ip uX^2\right)^{1/2}
 \le(n+1)\E|\ip uX|.
\]
For the upper bound, the density of $Y=\ip uX$ is even and nonincreasing
on the positive half-line by Brunn's section concavity theorem.
Layer cake expresses it as a probability mixture of uniform laws
on $[-S,S]$. Hence
$\E|Y|=\E S/2$ and $\E Y^2=\E S^2/3\ge(\E S)^2/3$.
For a fixed body, \eqref{pre:momentbounds} bounds its support function
between $\sqrt{\tau(n+2)/(2(n+1))}/c$ and $\sqrt{3\tau}/(2c)$.
The minimum and maximum of the support function are the inradius and
circumradius, respectively, as are the corresponding radial extrema.
Their quotient gives \eqref{pre:radialratio}.
\end{proof}

\section{Boundary reciprocity and ellipsoids}\label{sec:reciprocity}
This section does not assume the fixed-point equation. Let $n\ge2$
and let $L$ be a convex body containing the origin in its interior,
with $C^2$ support function $h_L$ and positive tangential Hessian.
Extend $h_L$ one-homogeneously away from the origin, and write
$\sigma$ for spherical probability measure.
Put
\[
 x_L(u)=\nabla h_L(u),\qquad
 \mu_L(\dd u)=\frac{h_L(u)}{n|L|}S_L(\dd u).
\]
In particular, $\mu_L$ is a probability measure with continuous
positive density. It is useful to allow nonsymmetric $L$ here.
Fixed bodies in the main theorem satisfy this regularity, as proved
in Section~\ref{sec:boundary}.

\subsection{The boundary moment chain}
For $s>0$ define
\begin{align}
 m_{L,s}(u)&=\int|\ip u{x_L(v)}|^s\mu_L(\dd v),\notag\\
 p_{L,s}(u,v)&=\frac{|\ip u{x_L(v)}|^s}{m_{L,s}(u)},\qquad
 P_{L,s}f(u)=\int p_{L,s}(u,v)f(v)\mu_L(\dd v).
 \label{str:chain}
\end{align}
This is a Markov operator. If $U_L$ is uniform in $L$, radial
integration gives the normalization
\begin{equation}\label{str:chainnormalization}
 m_{L,s}(u)=\frac{n+s}{n}\E|\ip u{U_L}|^s.
\end{equation}
For $s=1$ and $\Gamma L=cL$, this is exactly the operator $Q$
used in the classification argument below.

\begin{lemma}\label{str:stationary}
The kernel of $P_{L,s}^2$ is continuous and strictly positive on
$\Sn\times\Sn$. Consequently $P_{L,s}$ has a unique stationary
probability $\pi_{L,s}=w_{L,s}\mu_L$, where $w_{L,s}$ is continuous
and strictly positive.
\end{lemma}
\begin{proof}
All the kernels and denominators in \eqref{str:chain} are continuous,
and the denominators are positive. For fixed $u,v$, the two functions
$w\mapsto|\ip u{x_L(w)}|$ and $w\mapsto|\ip w{x_L(v)}|$
have zero sets with empty interior. For the first this follows from
strict convexity: an open boundary patch cannot lie in a hyperplane;
for the second it is immediate. Their positive sets are open and
dense. Their intersection therefore contains an open set of positive
$\mu_L$ measure, proving strict positivity of the two-step kernel.
Compactness gives a lower bound $\delta>0$ for that kernel.

A continuous Markov kernel on a compact space has a stationary
probability: take a weak limit of the Ces\`aro averages of the laws
of a chain starting at any point. The two-step minorization
$P_{L,s}^2(u,\cdot)\ge\delta\mu_L$ makes its action on differences
of probabilities a strict contraction in total variation, unless
$\delta=1$, when it is already constant. Hence the stationary
probability is unique. Applying the continuous two-step kernel to
this probability gives a continuous density, bounded below by
$\delta$.
\end{proof}

Reversibility means detailed balance with respect to the stationary
probability, rather than merely the existence of that probability.

\begin{theorem}[Reciprocity characterizes ellipsoids]\label{str:reversibility}
For $L$ as above, the following conditions are equivalent.
\begin{enumerate}
\item $L$ is a centered ellipsoid.
\item For some $s>0$, $P_{L,s}$ is reversible with respect to a
probability measure.
\item For every $s>0$, $P_{L,s}$ is self-adjoint on $L^2(\mu_L)$.
\item For every $u,v,w\in\Sn$, the boundary incidence factors satisfy
\begin{align}
 |\ip u{x_L(v)}|\,|\ip v{x_L(w)}|\,|\ip w{x_L(u)}|
 =|\ip v{x_L(u)}|\,|\ip w{x_L(v)}|\,|\ip u{x_L(w)}|.
 \label{str:cycles}
\end{align}
\end{enumerate}
In the reversible case, the stationary probability is $\mu_L$.
These characterizations are invariant under $GL(n,\R)$.
\end{theorem}

The elementary rigidity mechanism is local linear algebra, not a
classification of compact transformation groups.

\begin{lemma}[Local reciprocity]\label{str:localreciprocity}
Suppose a continuous positive function $b$ on a connected open
spherical patch $\Omega$ satisfies
\[
 b(u)\ip u{x_L(v)}=b(v)\ip v{x_L(u)}\qquad(u,v\in\Omega).
\]
Then $x_L(u)=b(u)A u$ on $\Omega$, for a symmetric matrix $A$.
Locally, $h_L(u)^2$ is the restriction of a quadratic form.
\end{lemma}
\begin{proof}
Set $y(u)=x_L(u)/b(u)$. Choose linearly independent
$u_1,\ldots,u_n\in\Omega$, and let $U,Y$ be the matrices with
columns $u_i,y(u_i)$, respectively. The reciprocity equations say
that $U^{\mathsf T}Y$ is symmetric. Thus $A=YU^{-1}$ is symmetric.
For every $v\in\Omega$ the same equations give
$U^{\mathsf T}y(v)=Y^{\mathsf T}v=U^{\mathsf T}Av$, proving $y(v)=Av$.
Since $h_L(u)=b(u)u^{\mathsf T}Au>0$ on the patch,
\[
 \nabla_{\Sn}\log h_L(u)
 =\frac{Au}{u^{\mathsf T}Au}-u
 =\nabla_{\Sn}\left(\tfrac12\log(u^{\mathsf T}Au)\right).
\]
Hence $h_L^2$ is a positive constant times $u^{\mathsf T}Au$
on each connected patch under consideration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{str:reversibility}]
If $h_L(u)=\sqrt{u^{\mathsf T}Hu}$ with $H\succ0$, then
$x_L(u)=Hu/h_L(u)$. Write
\[
 d_{n,s}=\int_{\Sn}|\ip uv|^s\dd\sigma(v).
\]
The cone measure of the ellipsoid is the image of spherical probability
under $\theta\mapsto H^{1/2}\theta$ followed by the normal map.
It follows that $m_{L,s}(u)=d_{n,s}h_L(u)^s$, and therefore
\begin{equation}\label{str:ellipsoidkernel}
 p_{L,s}(u,v)=
 \frac{|u^{\mathsf T}Hv|^s}{d_{n,s}h_L(u)^s h_L(v)^s}.
\end{equation}
This is symmetric, proving the third condition. That condition
implies the second.

Suppose the second holds. Detailed balance implies stationarity;
Lemma~\ref{str:stationary} gives a continuous positive density $w$
relative to $\mu_L$. Detailed balance, initially almost everywhere,
holds everywhere by continuity and full support. Taking positive
$s$th roots gives
\[
 b(u)|\ip u{x_L(v)}|=b(v)|\ip v{x_L(u)}|,
 \qquad b(u)=\left(\frac{w(u)}{m_{L,s}(u)}\right)^{1/s}>0.
\]
Around every point there is a connected patch on which both
incidence factors are positive for every pair of points. Remove
the absolute values there and apply Lemma~\ref{str:localreciprocity}.
It shows that $h_L^2$ is locally a quadratic form. The forms agree
on overlapping patches, since a quadratic polynomial vanishing
on an open subset of the sphere vanishes identically. The sphere
is connected for $n\ge2$, so there is a single symmetric $H$ with
$h_L(u)^2=u^{\mathsf T}Hu$ everywhere. Positivity of $h_L$ makes
$H$ positive definite. Thus the first condition holds.

Symmetric kernels satisfy the three-cycle identity, and their row
normalizations cancel from it. Taking $s$th roots proves the fourth
condition from the third. Conversely, suppose \eqref{str:cycles}.
Choose a small connected patch $\Omega$ with all incidence factors
positive, fix $u_0\in\Omega$, and put
\[
 b(u)=\frac{\ip{u_0}{x_L(u)}}{\ip u{x_L(u_0)}}.
\]
The cycle identity gives the hypothesis of
Lemma~\ref{str:localreciprocity} on $\Omega$. Its quadratic forms
patch together as before, so $L$ is an ellipsoid. Uniqueness in
Lemma~\ref{str:stationary} identifies the stationary probability
in that case as $\mu_L$.

For affine invariance, let $A\in GL(n,\R)$ and
$T_Au=A^{-\mathsf T}u/|A^{-\mathsf T}u|$. Cone measure pushes
forward under $T_A$, while $x_{AL}(T_Au)=Ax_L(u)$. Both the
numerator and denominator in \eqref{str:chain} acquire the same
factor $|A^{-\mathsf T}u|^{-s}$. Thus the chains are conjugate,
proving the claimed invariance.
\end{proof}

For example, this gives a nonnegative affine invariant which
vanishes exactly on centered ellipsoids. With
$j_s(u,v)=w_{L,s}(u)p_{L,s}(u,v)$, set
\begin{equation}\label{str:irreversibility}
 \mathfrak I_s(L)=\frac12\iint
 \bigl(\sqrt{j_s(u,v)}-\sqrt{j_s(v,u)}\bigr)^2
                   \mu_L(\dd u)\mu_L(\dd v).
\end{equation}
The two edge densities have total mass one, so
$0\le\mathfrak I_s(L)\le1$. Theorem~\ref{str:reversibility} shows
that $\mathfrak I_s(L)=0$ if and only if $L$ is a centered ellipsoid.
The unique stationary law in this construction exists for every
regular $L$; its existence alone does not imply reversibility.

\subsection{A sharp quadratic identity}
There is a second, entirely explicit form of the same geometric
rigidity. Here suppose $L=-L$, and use spherical probability $\sigma$.
Let $P_\ell$ denote projection onto degree-$\ell$ spherical harmonics.
Put
\begin{align}
 F(u)&=\tfrac12h_L(u)^2,&
 Y(u)&=\nabla F(u)=h_L(u)x_L(u),\notag\\
 H_L&=\int_{\Sn}D^2F(u)\dd\sigma(u),&
 g_L(u)&=h_L(u)^2-u^{\mathsf T}H_Lu,\label{str:quadraticdata}\\
 \mathfrak R(L)&=\iint
   \bigl(\ip u{Y(v)}-\ip v{Y(u)}\bigr)^2
                  \dd\sigma(u)\dd\sigma(v).\notag
\end{align}
Derivatives of homogeneous functions in this subsection are ambient
derivatives unless a spherical subscript is present.

\begin{theorem}[Exact reciprocity identity]\label{str:quadraticidentity}
The matrix $H_L$ is positive definite, and
$u^{\mathsf T}H_Lu=(P_0+P_2)h_L^2$ is the orthogonal projection
of $h_L^2$ onto the restrictions of quadratic forms. Hence $E_L$ below
is the unique best ellipsoid for this squared-support $L^2$ approximation. Moreover,
\begin{align}
 \mathfrak R(L)
 &=\frac2n\int|Y(u)-H_Lu|^2\dd\sigma(u)\notag\\
 &=\frac1{2n}\int\bigl(|\nabla_{\Sn}g_L|^2+4g_L^2\bigr)\dd\sigma
                                                        \label{str:exactidentity}\\
 &=\frac1{2n}\sum_{\substack{\ell\ge4\\\ell\ {
m even}}}
       \bigl(\ell(\ell+n-2)+4\bigr)\|P_\ell h_L^2\|_2^2.\notag
\end{align}
Consequently
\begin{equation}\label{str:sharpstability}
 \|h_L^2-h_{E_L}^2\|_2^2
 \le\frac{n}{2(n+3)}\mathfrak R(L),\qquad
 h_{E_L}(u)=\sqrt{u^{\mathsf T}H_Lu}.
\end{equation}
The constant is sharp in every dimension $n\ge2$. In particular,
$\mathfrak R(L)=0$ if and only if $L$ is a centered ellipsoid.
\end{theorem}
\begin{proof}
Since $h_L>0$ and its tangential Hessian is positive,
\[
 D^2F=\nabla h_L\nabla h_L^{\mathsf T}+h_LD^2h_L\succ0.
\]
This proves $H_L\succ0$. Homogeneity and the divergence theorem
on the Euclidean unit ball give
\begin{equation}\label{str:matrixmoment}
 H_L=n\int Y(u)u^{\mathsf T}\dd\sigma(u).
\end{equation}
Indeed the Hessian is homogeneous of degree zero, so its ball
average equals its spherical average. One may apply divergence on annuli
and let the inner radius tend to zero, avoiding differentiability at
the origin. In particular the matrix
on the right is symmetric.
For any square-integrable vector field $Y$, expansion of the double
integral in \eqref{str:quadraticdata} gives
\[
 \mathfrak R(L)=\frac2n\int|Y|^2\dd\sigma
       -2\tr\left(\left(\int Yu^{\mathsf T}\dd\sigma\right)^2\right).
\]
Using \eqref{str:matrixmoment} yields the first equality in
\eqref{str:exactidentity}; it is also the least-squares identity
for approximation of $Y$ by a linear vector field.

For completeness write $f=h_L^2$, $\bar f=\int f\dd\sigma$,
and $M_f=\int f(u)uu^{\mathsf T}\dd\sigma(u)$.
Spherical integration by parts gives
$\int u_i(\nabla_{\Sn}f)_j\dd\sigma=n(M_f)_{ij}-\delta_{ij}\bar f$.
Since $Y=fu+\nabla_{\Sn}f/2$, \eqref{str:matrixmoment} becomes
\begin{equation}\label{str:projectionmatrix}
 H_L=\frac{n(n+2)}2M_f-\frac n2\bar f\Id.
\end{equation}
The spherical fourth-moment formula identifies
$u^{\mathsf T}H_Lu=(P_0+P_2)f$. Thus $g_L$ has no components of
degree zero or two. Also
\[
 Y-H_Lu=g_Lu+\tfrac12\nabla_{\Sn}g_L,
\]
whose two terms are pointwise orthogonal. This gives the second
equality in \eqref{str:exactidentity}. The eigenvalues of the
spherical Laplacian give the last one. Evenness excludes odd
degrees. The first remaining eigenvalue is $4(n+2)$, and hence
\[
 \mathfrak R(L)\ge\frac{2(n+3)}n\|g_L\|_2^2,
\]
which is \eqref{str:sharpstability}.
For sharpness take $h_L(u)=\sqrt{1+\epsilon Z_4(u)}$, where $Z_4$
is a nonzero degree-four spherical harmonic and $\epsilon\ne0$
is sufficiently small. This is the support function of a regular
symmetric convex body, by $C^2$ closeness to the ball. Its defect
$g_L=\epsilon Z_4$ attains equality.
\end{proof}

Thus squared support functions turn the ellipsoid family into the
positive cone in the linear space of quadratic forms. The exact identity is
global, rather than a linearization at the ball; its constant has
no exceptional dimensions. The spherical defect itself depends on
the Euclidean coordinates. An affine invariant version is obtained
by applying it to $\widehat L=\Sigma_L^{-1/2}L$, where
$\Sigma_L=\Cov(U_L)$. Indeed $\widehat{AL}=O\widehat L$ for an
orthogonal $O$. The ellipsoid assignment
$L\mapsto\Sigma_L^{1/2}E_{\widehat L}$ is therefore affine
equivariant and returns $L$ whenever $L$ is an ellipsoid.

\section{Affine covariance as a spectral principle}\label{sec:affinestructure}
The eigenvalue and orthogonality used below are consequences of
affine covariance and homogeneity. They hold for all centroid moments.
For $s\ge1$ define the volume-normalized $L_s$ centroid body by
\[
 h_{\Gamma_s L}(u)^s=\E|\ip u{U_L}|^s.
\]
Suppose a regular $L$ satisfies $\Gamma_s L=cL$, and set
$F_A(u)=\ip u{Ax_L(u)}/h_L(u)$.

\begin{theorem}[Affine and moment identities]\label{str:affineidentity}
For every real matrix $A$,
\begin{equation}\label{str:affineeigen}
 P_{L,s}F_A=\frac{sF_A+\tr A}{n+s},\qquad
 \int F_A\dd\mu_L=\frac{\tr A}{n}.
\end{equation}
The kernel of $A\mapsto F_A$ is the Lie algebra of $\Aut(L)$.
For every continuously differentiable polynomial $T$,
\begin{equation}\label{str:momentidentity}
 \int F_A(u)T(x_L(u))\mu_L(\dd u)
 =\frac1n\E\bigl[(\tr A)T(U_L)+DT(U_L)[AU_L]\bigr].
\end{equation}
In inertia position, the rotational functions $F_A$, $A^{\mathsf T}=-A$,
are orthogonal to constants and all boundary quadratic functions,
and span an invariant subspace of dimension
$n(n-1)/2-\dim\Aut(L)$ on which $P_{L,s}$ acts by $s/(n+s)$.
\end{theorem}
\begin{proof}
The divergence theorem applied to $Ax\,|\ip ux|^s$ gives
\[
 \int_{\partial L}|\ip ux|^s\ip{Ax}{\nu(x)}\dd S(x)
 =(\tr A)c^s|L|h_L(u)^s
       +s c^s|L|h_L(u)^{s-1}\ip u{Ax_L(u)}.
\]
Here differentiation of the fixed-point equation was used for the
second term; for $s=1$ differentiation is justified by dominated
convergence. Divide by $n|L|m_{L,s}(u)$ and use
\eqref{str:chainnormalization}. This proves the first identity in
\eqref{str:affineeigen}. Applying divergence to $Ax$, or to
$Ax\,T(x)$, proves the second and \eqref{str:momentidentity}.
Finally $F_A=0$ says that the derivative of $h_L$ along
$e^{tA^{\mathsf T}}u$ vanishes, equivalently $e^{tA}L=L$.
In inertia position these automorphisms are orthogonal. Taking
$T(x)=xx^{\mathsf T}$ in \eqref{str:momentidentity} gives
\[
 \int F_Axx^{\mathsf T}\dd\mu_L
 =\frac1n\bigl((\tr A)\Sigma_L+A\Sigma_L+\Sigma_LA^{\mathsf T}\bigr),
\]
which vanishes for skew $A$ and scalar $\Sigma_L$. Rank--nullity
proves the dimension assertion.
\end{proof}

\begin{corollary}[A spectral certificate for symmetry]\label{str:spectralcertificate}
Let $\Pi$ be orthogonal projection in $L^2(\mu_L)$ onto constants
and boundary quadratic functions. Put
$B_{L,s}=P_{L,s}(I-\Pi)$ and $\lambda_s=s/(n+s)$.
In inertia position,
\begin{equation}\label{str:HSbound}
 \left(\frac{n(n-1)}2-\dim\Aut(L)\right)\lambda_s^2
 \le\|B_{L,s}\|_{\mathrm{HS}}^2.
\end{equation}
If $\|B_{L,s}\|_{L^2\to L^2}<\lambda_s$, then $L$ is a ball in
this position, and hence an ellipsoid before normalization.
\end{corollary}
\begin{proof}
For an orthonormal basis $e_j$ of the rotational subspace,
$\Pi e_j=0$ and $B_{L,s}e_j=\lambda_s e_j$.
The Hilbert--Schmidt norm bounds the sum of the squared norms of
these images, proving \eqref{str:HSbound}. The strict operator-norm
bound forces every rotational function to vanish. Thus every
one-parameter rotation preserves $L$, and $SO(n)$ invariance makes
$L$ a ball. This argument uses neither reversibility nor stationarity
of the reference cone measure.
\end{proof}

\subsection{Relation to the fixed-point classification}
For the ordinary centroid equation, Theorem~\ref{str:affineidentity}
explains the universal eigenvalue $1/(n+1)$ and the role of quadratic
regression. Corollary~\ref{str:spectralcertificate} is the abstract
form of the symmetry estimates in the classification proof.
Theorem~\ref{str:reversibility} and
Theorem~\ref{str:quadraticidentity} identify their geometric target:
a reciprocal boundary map, equivalently a quadratic squared support
function.

A shorter proof of the fixed-point theorem would follow from a
direct implication
\begin{equation}\label{str:directtarget}
 \Gamma L=cL\quad\Longrightarrow\quad
 P_{L,1}\ \hbox{is reversible},
 \qquad\hbox{or directly}\quad\mathfrak R(L)=0.
\end{equation}
No direct proof of this implication is supplied here. The detailed
classification argument below is still needed; after that argument,
\eqref{str:directtarget} follows as a corollary. Thus the reciprocity
theorems are independent structural characterizations, and are not
being used as an unproved replacement for the difficult step.

There is a precise warning against confusing an affine identity
with detailed balance. At a fixed body, any stationary probability
$\pi$ for $P_{L,s}$ satisfies, by \eqref{str:affineeigen},
\[
 \int F_A\dd\pi=\frac{\tr A}{n},\qquad
 \int\frac{x_L(u)u^{\mathsf T}}{h_L(u)}\pi(\dd u)=\frac1n\Id.
\]
Cone measure satisfies the same moment identities. Equality of these
finitely many moments is not by itself an identification of the two
measures or a proof of detailed balance.

\section{A signed spherical moment gap and low dimensions}\label{sec:finite}
\begin{proposition}\label{prop:lowdim}
If $2\le n\le25$ and $K$ satisfies \eqref{eq:fixed}, then $K$ is a
centered ellipsoid and $c=a_n$.
\end{proposition}

Let $\sigma$ denote spherical probability measure and define
\begin{equation}\label{pre:cosine}
 b_n=\int_{\Sn}|\ip uv|\dd\sigma(v)
 =\frac{2\kappa_{n-1}}{n\kappa_n},\qquad
 \C f(u)=b_n^{-1}\int_{\Sn}|\ip uv|f(v)\dd\sigma(v).
\end{equation}
Thus $\C1=1$ and $a_n=nb_n/(n+1)$.
For $r=\rho_K$, polar integration gives
\begin{equation}\label{pre:radialidentity}
 h_{\T K}=\frac{\C(r^{n+1})}{\int r^n\dd\sigma}.
\end{equation}
Inertia position implies the exact identity
\begin{equation}\label{pre:quadraticcancel}
 P_2(r^{n+2})=0,
\end{equation}
where $P_\ell$ denotes orthogonal projection onto degree-$\ell$ spherical
harmonics: integrate any homogeneous harmonic quadratic over $K$ in
polar coordinates to obtain \eqref{pre:quadraticcancel}.

\begin{lemma}\label{pre:multipliers}
The even cosine-transform multipliers are
\begin{equation}\label{pre:multiplierformula}
 \mu_0=1,\qquad
 \mu_{2j}=(-1)^{j-1}
 \frac{\Gamma(j-1/2)\Gamma((n+1)/2)}
      {2\sqrt\pi\,\Gamma(j+(n+1)/2)}\quad(j\ge1).
\end{equation}
In particular,
\[
 \mu_2=\frac1{n+1},\quad
 \mu_4=-\frac1{(n+1)(n+3)},\quad
 \mu_6=\frac3{(n+1)(n+3)(n+5)},
 \quad
 \frac{\mu_{\ell+2}}{\mu_\ell}=-\frac{\ell-1}{\ell+n+1}
\]
for even $\ell\ge2$. Thus $\mu_\ell\le\mu_6$ for every even $\ell\ge4$.
\end{lemma}
\begin{proof}
For $n\ge3$, formula~\eqref{pre:multiplierformula} follows from
Funk--Hecke; see also \cite[Section~3]{Reuter} with normalization
\eqref{pre:cosine}.
For $n=2$, the Fourier series of $|\cos t|$ gives
$\mu_{2j}=(-1)^{j-1}/(4j^2-1)$, which is the same formula.
The recurrence follows by the Gamma identity. Its ratio has absolute
value less than one, and the signs alternate after degree two.
\end{proof}

In this section $K$ is a fixed body in inertia position. Write $r=\rho_K$ and
\begin{equation}\label{low:moments}
 A_j=\int_{\Sn}r^{n+j}\dd\sigma\quad(j=0,1,2),\qquad
 f=r^{n+1},\qquad \Delta=A_0A_2-A_1^2.
\end{equation}
Cauchy--Schwarz gives $\Delta\ge0$, with equality exactly when $r$ is constant.

\begin{lemma}\label{low:P2}
Under \eqref{pre:quadraticcancel},
\begin{equation}\label{low:P2bound}
 \norm{P_2 f}_2^2\le\frac{n+2}{2}\Delta.
\end{equation}
\end{lemma}
\begin{proof}
Put $\dd\nu=r^{n+2}\dd\sigma/A_2$ and $g=1/r$.
Then $\E_\nu vv^{\mathsf T}=\Id/n$ and
$\Var_\nu g=\Delta/A_2^2$. The trace-free symmetric matrix
\[
 S=\E_\nu[(g-\E_\nu g)vv^{\mathsf T}]
\]
satisfies, for every trace-free symmetric $U$,
\[
 |\tr(US)|^2\le\Var_\nu(g)\E_\nu(v^{\mathsf T}Uv)^2
 \le\frac{\Var_\nu(g)}n\tr(U^2).
\]
The second inequality uses $(v^{\mathsf T}Uv)^2\le v^{\mathsf T}U^2v$.
Taking $U=S$ gives $\tr(S^2)\le\Delta/(nA_2^2)$.
The trace-free moment matrix of $f$ is
$M_f=\int f(v)(vv^{\mathsf T}-\Id/n)\dd\sigma=A_2S$.
The spherical fourth-moment identity yields
\[
 P_2f(u)=\frac{n(n+2)}2u^{\mathsf T}M_fu,
 \qquad \norm{P_2f}_2^2=\frac{n(n+2)}2\tr(M_f^2).
\]
Substitution proves \eqref{low:P2bound}.
\end{proof}

\begin{lemma}\label{low:variance}
If $\max r/\min r\le q$, then
\begin{equation}\label{low:variancebound}
 \Var_\sigma(f)\le\Lambda_n(q)\Delta,
 \qquad \Lambda_n(q)=q^{-n}\left(\sum_{j=0}^nq^j\right)^2.
\end{equation}
Here $\Lambda_n(1)=(n+1)^2$.
\end{lemma}
\begin{proof}
For positive $s,t$ with $s/t\in[q^{-1},q]$,
\[
 \frac{(s^{n+1}-t^{n+1})^2}{s^nt^n(s-t)^2}
 =\left(\sum_{j=0}^n(s/t)^{j-n/2}\right)^2\le\Lambda_n(q).
\]
The expression is invariant under $s/t\mapsto t/s$ and is increasing
for $s/t\ge1$: opposite powers pair into increasing hyperbolic cosines.
Integrate the undivided inequality and use
\[
 \Var_\sigma f=\frac12\iint(f(u)-f(v))^2\dd\sigma(u)\dd\sigma(v),
 \quad
 \Delta=\frac12\iint r(u)^nr(v)^n(r(u)-r(v))^2
                                  \dd\sigma(u)\dd\sigma(v).
\]
\end{proof}

\begin{proposition}\label{low:criterion}
A fixed body is an ellipsoid if its inertia-position radial ratio is
at most $q$ and
\begin{equation}\label{low:criterionformula}
 6\Lambda_n(q)<p(n),\qquad p(n)=n^3+8n^2+18n+6.
\end{equation}
\end{proposition}
\begin{proof}
Since $h_K\ge r$, \eqref{pre:radialidentity} and $c\ge a_n$ imply
\[
 A_2\le\int f h_K\dd\sigma
 =\frac{a_n}{cA_0}\ip f{\C f}_{L^2(\sigma)}
 \le A_0^{-1}\ip f{\C f}_{L^2(\sigma)}.
\]
Thus $\Delta\le\ip f{\C f}-A_1^2$.
Since $f$ is even, retaining the signs of the multipliers in Lemma~\ref{pre:multipliers},
and then using Lemmas~\ref{low:P2} and \ref{low:variance}, gives
\begin{align*}
 \Delta
 &\le(\mu_2-\mu_6)\norm{P_2f}_2^2+\mu_6\Var_\sigma f\\
 &\le\left[\frac{n+2}{2}(\mu_2-\mu_6)+\mu_6\Lambda_n(q)\right]\Delta.
\end{align*}
The bracket equals
\[
 \Theta_n(q)=\frac{(n+2)^2(n+6)+6\Lambda_n(q)}
                    {2(n+1)(n+3)(n+5)}.
\]
Since $2(n+1)(n+3)(n+5)-(n+2)^2(n+6)=p(n)$,
\eqref{low:criterionformula} says $\Theta_n(q)<1$.
Consequently $\Delta=0$, and $r$ is constant.
\end{proof}

\begin{lemma}\label{low:endpoints}
For $q_*=601/500$, inequality \eqref{low:criterionformula} holds for
every integer $3\le n\le25$.
\end{lemma}
\begin{proof}
Let $t=\frac12\log q_*>0$ and, for real $x\ge3$, put
\[
 F(x)=\log\frac{6\sinh^2((x+1)t)}{p(x)\sinh^2t}.
\]
For integer $n$, $e^{F(n)}=6\Lambda_n(q_*)/p(n)$.
Using $\sinh y\ge y$ and differentiating twice gives
\[
 F''(x)\ge\frac{W(x)}{(x+1)^2p(x)^2},\qquad
 W(x)=x^6+6x^5-5x^4-60x^3+20x^2+276x+156.
\]
Indeed, the numerator is
$(x+1)^2(p'(x)^2-p''(x)p(x))-2p(x)^2$.
The polynomial $x^3+6x^2-5x-60$ is increasing and equals $6$ at $x=3$.
Writing $W=x^3(x^3+6x^2-5x-60)+20x^2+276x+156$ proves $F''>0$.
Hence the maximum of $F$ on $[3,25]$ is at an endpoint.
At $n=3$, monotonicity in $q$ gives
\[
 6\Lambda_3(q_*)<6\Lambda_3(5/4)
 =6\cdot\frac{136161}{8000}<159=p(3).
\]
At $n=25$, the integer inequality $601^{13}<11\cdot500^{13}$ gives
\[
 \Lambda_{25}(q_*)
 =\frac{q_*}{(q_*-1)^2}(q_*^{13}-q_*^{-13})^2
 <\frac{300500}{10201}\left(\frac{120}{11}\right)^2.
\]
The desired comparison with $p(25)=21081$ is precisely
$25963200000<26020721001$.
Both endpoint values are negative, so $F<0$ on the whole interval.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lowdim}]
Put $K$ in inertia position.
For $n=2$, Lemma~\ref{pre:moments} gives
$Q_2=\sqrt{9/8}<5/4$, and the exact comparison
\[
 6\Lambda_2(5/4)=\frac{11163}{200}<82=p(2)
\]
allows us to apply Proposition~\ref{low:criterion}.
Now suppose $3\le n\le25$. Lemma~\ref{pre:moments} yields
\[
 (\max r/\min r)^2\le Q_n^2\le Q_{25}^2=13/9<(601/500)^2;
\]
the last comparison is $3250000<3250809$.
Proposition~\ref{low:criterion} and Lemma~\ref{low:endpoints} show that
$K$ is a ball in this position. Undoing the linear map gives an ellipsoid;
\eqref{eq:equivariance} then gives $c=a_n$.

\end{proof}

\section{The boundary operator and quadratic orthogonality}\label{sec:boundary}
Work in inertia position \eqref{eq:inertia}.
Write $h=h_K$ and $x(u)=\nabla h(u)$, with $h$ extended
one-homogeneously to $\R^n\setminus\{0\}$.

The regularity needed here follows directly from slicing. For unit
$u$ and $v\perp u$,
\begin{equation}\label{eq:slice}
 D^2h_{\Gamma K}(u)[v,v]
 =\frac2V\int_{K\cap u^\perp}\ip vx^2\dd\mathcal H^{n-1}(x)>0
 \quad(v\ne0).
\end{equation}
The section integral is continuous in $u,v$: polar integration in the
section expresses it as an integral of the continuous radial function
of $K$ to the power $n+1$. Thus $h_{\Gamma K}$ is $C^2$ away from
zero with positive tangential Hessian. By \eqref{eq:fixed}, the same
is true for $h$. In particular $x(u)$ parametrizes the boundary by its
outer normal, and its cone probability measure is
\begin{equation}\label{eq:cone}
 \mu(\dd u)=\frac{h(u)}{nV}S_K(\dd u).
\end{equation}
This measure has a continuous positive density and full support.

For a real matrix $A$, define
\begin{equation}\label{eq:affine}
 F_A(u)=\frac{\ip u{Ax(u)}}{h(u)}.
\end{equation}
Let $Q$ have kernel, relative to $\mu$,
\begin{equation}\label{eq:kernel}
 q(u,v)=\frac{n}{(n+1)c}\frac{|\ip u{x(v)}|}{h(u)}.
\end{equation}
It is a compact integral operator on $L^2(\mu)$.

\begin{lemma}[Affine regression]\label{lem:regression}
One has $Q1=1$ and, for every real matrix $A$,
\begin{equation}\label{eq:regression}
 QF_A=\frac{F_A+\tr A}{n+1},\qquad
 \int F_A\dd\mu=\frac{\tr A}{n}.
\end{equation}
The kernel of $A\mapsto F_A$ is the Lie algebra $\mathfrak g_K$ of
$\Aut(K)$. In inertia position $\mathfrak g_K\subset\mathfrak{so}(n)$.
\end{lemma}
\begin{proof}
This is the case $s=1$ of Theorem~\ref{str:affineidentity}, since
\eqref{str:chainnormalization} identifies $Q=P_{K,1}$.
The regularity needed there was established in \eqref{eq:slice}.
\end{proof}

\begin{lemma}[Quadratic orthogonality]\label{lem:orthogonal}
For every skew-symmetric matrix $A$,
\begin{equation}\label{eq:orthogonal}
 \int F_A\dd\mu=0,\qquad
 \int F_A(u)x(u)x(u)^{\mathsf T}\mu(\dd u)=0.
\end{equation}
Consequently the invariant subspace
\[
 \mathcal R=\{F_A:A\in\mathfrak{so}(n)\},\qquad
 Q|_{\mathcal R}=\frac1{n+1}\Id,
\]
is orthogonal to constants and to all functions $u\mapsto x(u)^{\mathsf T}Bx(u)$.
Its dimension is
\begin{equation}\label{eq:rotationdimension}
 m:=\dim\mathcal R=\frac{n(n-1)}2-d.
\end{equation}
\end{lemma}
\begin{proof}
The moment identity \eqref{str:momentidentity}, with $T(x)=xx^{\mathsf T}$, gives, for $\Sigma=\Cov(U)$,
\begin{align*}
 \int F_A(u)x(u)x(u)^{\mathsf T}\mu(\dd u)
 &=\frac1{nV}\int_{\partial K}xx^{\mathsf T}\ip{Ax}{\nu(x)}\dd S(x)\\
 &=\frac1n\bigl((\tr A)\Sigma+A\Sigma+\Sigma A^{\mathsf T}\bigr).
\end{align*}
For skew $A$ this vanishes by \eqref{eq:inertia}. The other assertions
follow from Lemma~\ref{lem:regression} and rank--nullity.
\end{proof}

\begin{theorem}[Quadratic symmetry bound]\label{thm:dimension}
For a fixed body in dimension $n\ge26$,
\begin{equation}\label{eq:dimension}
 d>D(n):=\frac{n(n-1)}2-\frac6{25}(n+1)^2
       =\frac{13n^2-49n-12}{50}.
\end{equation}
\end{theorem}
\section{A scalar quadratic approximation}
\begin{lemma}[Exponential comparison]\label{lem:exponential}
Let $Y\ge0$ have a log-concave density and $\E Y=1$, and let
$\xi$ have the exponential density $e^{-y}$ on $[0,\infty)$.
For every convex function $H$ for which the expectations exist,
\begin{equation}\label{eq:convexorder}
 \E H(Y)\le\E H(\xi).
\end{equation}
\end{lemma}
\begin{proof}
Write $S(t)=\mathbb P(Y>t)$. Log-concavity of the density implies
that $S$ is log-concave. For example,
$S(t)/f(t)=\int_0^\infty f(t+s)/f(t)\dd s$ is nonincreasing on
the positive support, so the hazard rate is nondecreasing.
Since $S(0)=1$, the concave function $\log S(t)+t$ shows that
$S(t)-e^{-t}$ changes sign at most once, from positive to negative.
Its integral is zero because $\E Y=\E\xi=1$.
It follows that
\[
 \E(Y-a)_+=\int_a^\infty S(t)\dd t\le e^{-a}
 =\E(\xi-a)_+\qquad(a\ge0).
\]
Together with equality of means, this proves \eqref{eq:convexorder}
by the representation of a convex function as an affine function plus
a positive integral of hinges. Approximation gives the asserted
integrable generality.
\end{proof}

Put
\begin{equation}\label{eq:polynomials}
 R(y)=y-\frac23-\frac{y^2}{5},\qquad
 P(y)=R(y)^2,\qquad P_t(y)=P(y)+tyP'(y).
\end{equation}

\begin{lemma}[Uniform scalar bound]\label{lem:scalar}
For $Y$ as in Lemma~\ref{lem:exponential} and $0\le t\le1/26$,
\begin{equation}\label{eq:scalar}
 \E P_t(Y)<\frac6{25}(1+t)^2.
\end{equation}
\end{lemma}
\begin{proof}
Set $z=11/6$. For $\eta\in\{0,1/26\}$ let $L_\eta$ be the tangent
line to $P_\eta$ at $z$, and put $H_\eta=\max(P_\eta,L_\eta)$.
Direct factorization gives
\begin{align}
 P_0(y)-L_0(y)
 &=\frac{(y-z)^2}{300}(12y^2-76y+61),\label{eq:factor0}\\
 P_{1/26}(y)-L_{1/26}(y)
 &=\frac{(y-z)^2}{780}(36y^2-216y+151).\label{eq:factor26}
\end{align}
In each case the quadratic factor has two roots $r_-<z<r_+$.
The function $H_\eta$ equals $P_\eta$ outside $[r_-,r_+]$ and
$L_\eta$ inside. It is convex. Indeed, outside this interval the
quadratic factor, the product of its derivative with $y-z$, and
$(y-z)^2$ times its second derivative are all nonnegative. Hence
$P_\eta''\ge0$ there. At the two joining points the derivative jumps
upwards, since $(P_\eta-L_\eta)'$ is negative at $r_-$ and positive
at $r_+$.

Appendix~\ref{app:certificate} proves the exact bounds
\begin{equation}\label{eq:endpointbounds}
 \E H_0(\xi)<\frac6{25},\qquad
 \E H_{1/26}(\xi)<\frac{129}{500}.
\end{equation}
For $0\le t\le1/26$, the convex function
\[
 \widetilde H_t=(1-26t)H_0+26tH_{1/26}
\]
majorizes $P_t$, because $P_t=(1-26t)P_0+26tP_{1/26}$.
Lemma~\ref{lem:exponential} therefore gives
\[
 \E P_t(Y)\le\E\widetilde H_t(Y)
 \le\E\widetilde H_t(\xi)
 <\frac6{25}+\frac{117}{250}t
 \le\frac6{25}(1+t)^2.
\]
The last inequality follows from $117/250<12/25$.
\end{proof}

\section{Proof of the symmetry bound}
For a homogeneous function $F$ of degree $j\ge0$, polar integration,
or divergence applied to $xF(x)$, gives
\begin{equation}\label{eq:transfer}
 \int F(x(v))\mu(\dd v)=\frac{n+j}{n}\E F(U).
\end{equation}
Fix $u\in\Sn$, put $s_u=\E|\ip uU|=ch(u)$, and define
\[
 Y=\frac{|\ip uU|}{s_u},\qquad
 Y_u(v)=\frac{|\ip u{x(v)}|}{s_u}.
\]
The variable $Y$ has a log-concave density on $[0,\infty)$ and mean
one. Here the one-dimensional marginal of the symmetric uniform
measure on $K$ is log-concave by \cite{BL}, and taking its absolute value restricts
that even density to the positive half-line.
By \eqref{eq:transfer}, applied to the monomials in $P$,
\begin{equation}\label{eq:transferP}
 \int P(Y_u(v))\mu(\dd v)
 =\E\left[P(Y)+\frac YnP'(Y)\right]
 =\E P_{1/n}(Y).
\end{equation}
Since $q(u,v)=nY_u(v)/(n+1)$, Lemma~\ref{lem:scalar} yields
\begin{equation}\label{eq:rowerror}
 \int\left[
 q(u,v)-\frac n{n+1}\left(\frac23+\frac{Y_u(v)^2}{5}\right)
 \right]^2\mu(\dd v)<\frac6{25}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
Choose an orthonormal basis $e_1,\ldots,e_m$ of $\mathcal R$.
Lemma~\ref{lem:orthogonal} makes each $e_j$ orthogonal to the
quadratic function subtracted in \eqref{eq:rowerror}. Bessel's
inequality and $Qe_j=e_j/(n+1)$ give, pointwise in $u$,
\begin{align*}
 \frac1{(n+1)^2}\sum_{j=1}^m e_j(u)^2
 &=\sum_{j=1}^m\left|\int q(u,v)e_j(v)\mu(\dd v)\right|^2\\
 &\le\int\left[
 q(u,v)-\frac n{n+1}\left(\frac23+\frac{Y_u(v)^2}{5}\right)
 \right]^2\mu(\dd v)<\frac6{25}.
\end{align*}
Integrating over $u$ proves $m<(6/25)(n+1)^2$.
Now use \eqref{eq:rotationdimension}.
This argument uses neither self-adjointness of $Q$ nor stationarity
of $\mu$.
\end{proof}

\section{Compact-group facts}
Put $g(t)=t^2/4-3t/4$.
We use the maximal-subgroup classification in
\cite[Theorem~2.2, Lemma~2.8(iv), and Appendix]{Kollross}.
Specifically, for $N\ge10$, a maximal proper connected subgroup of
$SO(N)$ of dimension at least $g(N)$ is symmetric.
The possibilities are $SO(a)\times SO(N-a)$ and $U(N/2)$.
For $SU(m)$, a maximal proper connected subgroup of dimension at least
$m^2/2-m$ is symmetric; the possibilities are $SO(m)$, $Sp(m/2)$,
and $S(U(a)\times U(m-a))$.
These are subgroup dimension statements and do not require
a hyperpolar action.

\begin{lemma}\label{lem:groupgap}
Let $N\ge10$, and let $H\subset SO(N)$ be closed, connected, and
real irreducible. If $\dim H>g(N)$, then either $H=SO(N)$ or
$N=2m$ and $SU(m)\subset H\subset U(m)$ after orthogonal conjugation.
In either case $H$ is transitive on the unit sphere.
\end{lemma}
\begin{proof}
If $H\ne SO(N)$, a maximal proper connected subgroup $M$ containing
it is irreducible. The preceding classification forces $M=U(m)$,
where $N=2m$ and $m\ge5$.
The representation of $H$ on $\mathbb C^m$ is complex irreducible,
since a complex invariant subspace would also be a real one.
Schur's lemma makes the Lie algebra center scalar, of dimension at
most one. Thus $S=[H,H]\subset SU(m)$ is complex irreducible and
\[
 \dim S\ge\dim H-1>m^2-\tfrac32m-1.
\]
For $m\ge5$ this is larger than both $m^2/2-m$ and $m(m+1)/2$.
If $S$ were proper, place it in a maximal proper connected subgroup
of $SU(m)$. The subgroup must be symmetric. Irreducibility excludes
the block-unitary case, while the other two cases have dimension
at most $m(m+1)/2$, a contradiction.
Hence $S=SU(m)$.
\end{proof}

\begin{lemma}\label{lem:properdimension}
For every $m\ge5$, a proper closed connected subgroup of $SO(m)$
has dimension at most $(m-1)(m-2)/2$.
\end{lemma}
\begin{proof}
For $m\ge10$, the maximal-subgroup statement above proves the claim:
below its threshold the bound is immediate; above it the largest
orthogonal block has dimension $(m-1)(m-2)/2$, and
$\dim U(m/2)=m^2/4$ is no larger.
For $m=5,6,7,8,9$, the respective maximal dimensions of proper
connected subgroups are $6,10,15,21,28$, by the same maximal-subgroup
classification and the low-degree representations in its Appendix.
At $m=8$ this includes the nonstandard $Spin(7)$ embedding.
\end{proof}

Here and subsequently group names in representation lists denote
their images, so finite central kernels do not affect the statements.

\begin{lemma}[Small irreducible images]\label{lem:smallgroups}
Let $5\le p\le9$ and let $L\subset SO(p)$ be closed, connected, and
real irreducible. Under the indicated dimension assumption, the
possible images are as follows:
\begin{center}
\small
\begin{tabular}{@{}ccl@{}}
\toprule
$p$& dimension assumption & possible images\\
\midrule
$5$&$\dim L\ge4$&$SO(5)$\\
$6$&$\dim L\ge7$&$SU(3),\,U(3),\,SO(6)$\\
$7$&$\dim L\ge9$&$G_2,\,SO(7)$\\
$8$&$\dim L\ge10$&
$Sp(2),\,Sp(2)U(1),\,Sp(2)Sp(1),\,SU(4),\,U(4),\,Spin(7),\,SO(8)$\\
$9$&$\dim L\ge10$&$SO(9)$\\
\bottomrule
\end{tabular}
\end{center}
Every image in the table is sphere-transitive.
\end{lemma}
\begin{proof}
We use the maximal-subgroup and low-degree highest-weight lists
of \cite[Theorem~2.2 and Appendix]{Kollross}.
For clarity, the small nontransitive simple representations excluded
by the dimension assumptions are the five-dimensional representation
of $SO(3)$ and the eight-dimensional adjoint representation of $SU(3)$.
The nine-dimensional tensor representation of $SO(3)\times SO(3)$
has group dimension six. In the eight-dimensional row, the dimensions of the displayed
images are respectively $10,11,13,15,16,21,28$.
Thus the irreducible eight-dimensional images of dimension greater
than sixteen are precisely $Spin(7)$ and $SO(8)$.
The standard $SU(3)$, standard $G_2$, and spin $Spin(7)$ actions have
no nontrivial real representations of dimension smaller than $6,7,7$,
respectively. These facts also follow directly from the low-degree
highest-weight tables in \cite[Appendix]{Kollross}.
The orthogonal, unitary, and quaternionic standard actions are
sphere-transitive. The exceptional standard actions have the familiar
homogeneous-space descriptions
$G_2/SU(3)=\mathbb S^6$ and
$Spin(7)/G_2=\mathbb S^7$.

Here is more detail on the exhaustion behind this small table.
Split a compact Lie algebra into its center and simple ideals,
and use the real, complex, and quaternionic types of its irreducible
module. The simple low-degree possibilities, besides realifications
of the classical standard modules, are the odd-dimensional
$SO(3)$ modules, the eight-dimensional real quaternionic $SU(2)$
module, the adjoint $SU(3)$ module of real dimension eight,
the standard $G_2$ module of dimension seven, and the spin $Spin(7)$
module of dimension eight. The $SO(3)$ and $SU(2)$ images have Lie algebra dimension three,
and the adjoint $SU(3)$ image has Lie algebra dimension eight.
They are below the relevant dimension thresholds in the table.
Here the quaternionic $SU(2)$ module has complex degree four and
real dimension eight; complex degree is not substituted for real
dimension in this check. For nonsimple images, the
low-dimensional real tensor possibilities $2\otimes3$,
$2\otimes4$, and $3\otimes3$ have dimensions of their acting groups
at most $4,7,6$, respectively. The quaternionic tensor case above
these thresholds is $Sp(2)Sp(1)$ on $\mathbb H^2$; $Sp(2)$ already
acts transitively on its unit sphere. The possible scalar
central factors give exactly the unitary and $Sp(2)U(1)$ extensions
listed above. The $Spin(7)$ and $G_2$ actions are the standard
exceptional transitive sphere actions. Thus the dimension bounds
in the table exclude all nontransitive cases; mere containment
in a transitive maximal subgroup is not being used to assert
transitivity of an arbitrary subgroup.
\end{proof}

For use in lifting group factors, we also need the following elementary
estimate.
\begin{lemma}[A small real representation bound]\label{lem:smallrep}
For $m\ge5$, every nontrivial real representation of
$\mathfrak{su}(m)$ has dimension at least $2m$.
\end{lemma}
\begin{proof}
The Weyl dimension formula implies that every nontrivial complex
irreducible representation other than the standard representation and
its dual has dimension at least $\binom m2\ge2m$. Here is the elementary
highest-weight check. Dimension is nondecreasing in each fundamental
weight coefficient. An interior fundamental weight has dimension
$\binom mj\ge\binom m2$, while the remaining nonstandard possibilities
dominate $2\omega_1$, $2\omega_{m-1}$, or
$\omega_1+\omega_{m-1}$, of dimensions $m(m+1)/2$, $m(m+1)/2$, and
$m^2-1$, respectively. In the complexification of a real representation,
the standard representation and its distinct conjugate dual occur with
equal multiplicity. Their joint real dimension is at least $2m$.
\end{proof}

\begin{equation}\label{eq:gapcrossing}
 D(n)-g(n)=\frac{(n-24)(n+1)}{100}>0\qquad(n\ge26).
\end{equation}
\section{Reflection symmetries and planar rotations}
The following argument applies to reflections in the full automorphism
group, including reflections outside its identity component.

\begin{lemma}\label{lem:positive}
Let $T$ be a compact integral operator with nonnegative bounded kernel
on $L^2$ of a finite measure space. Suppose the kernel of $T^2$ is
strictly positive almost everywhere. Two strictly positive
eigenfunctions of $T$ with the same positive eigenvalue are proportional.
\end{lemma}
\begin{proof}
The assertion is immediate if the $L^2$ space is one dimensional.
Otherwise put $S=T^2$.
Strict positivity of its kernel makes $S$ positivity improving:
$Sf>0$ almost everywhere whenever $0\ne f\ge0$.
In particular $S$ is irreducible as a positive operator on the Banach
lattice $L^2$: no proper nonzero closed ideal, represented by functions
supported on a proper measurable subset, can be invariant.
The operator $S$ is compact.
The Jentzsch--Krein--Rutman theorem therefore applies in exactly this
setting; see \cite[Section~6, Theorem~16]{BMS}.
It says that the only eigenvalue admitting a positive eigenfunction
is the positive spectral radius, and its eigenspace is one dimensional.
If $Tf=\lambda f$ with $\lambda>0$ and $f>0$ almost everywhere,
then $Sf=\lambda^2f$.
The two eigenfunctions in the assertion must consequently belong
to the same one-dimensional eigenspace of $S$.
\end{proof}

\begin{lemma}[Two orthogonal reflections]\label{lem:tworeflections}
If a fixed body in inertia position is invariant under the hyperplane
reflections with two orthogonal normals, it is invariant under all
rotations in the plane of those normals.
\end{lemma}
\begin{proof}
Choose orthonormal coordinates in which the two normals are $e_i,e_j$,
and let $R_i,R_j$ be their reflections.
Put $D=\{u\in\Sn:u_i,u_j>0\}$ and $\mu_D=4\mu|_D$.
The doubly odd restriction of $Q$ has kernel
\[
 k(u,v)=\tfrac14\bigl(q(u,v)-q(u,R_iv)-q(u,R_jv)+q(u,R_iR_jv)\bigr)
\]
relative to $\mu_D$. Inertia-position strict convexity and reflection
symmetry imply $x_i(v),x_j(v)>0$ on $D$.
With $a=u_ix_i(v)>0$, $b=u_jx_j(v)>0$, and
$z=\sum_{\ell\ne i,j}u_\ell x_\ell(v)$, this kernel is a positive
factor times
\[
 |z+a+b|-|z-a+b|-|z+a-b|+|z-a-b|.
\]
The expression is nonnegative, and is positive when $|z|<a+b$:
it equals the integral of $2\delta_0(z+s+t)$ over
$[-a,a]\times[-b,b]$.

For $v_0=(e_i+e_j)/\sqrt2$, the automorphism $-R_iR_j$ fixes $v_0$
and negates its orthogonal complement outside the $(i,j)$ plane.
Equivariance of the gradient therefore gives
$x_\ell(v_0)=0$ for $\ell\ne i,j$.
Thus $k(u,v_0)>0$ and $k(v_0,w)>0$ for all $u,w\in D$.
Continuity and full support imply strict positivity of the kernel
of $T^2$, where $T$ is this restricted operator.
The two functions
\[
 F_{E_{ij}}=\frac{u_ix_j(u)}{h(u)},\qquad
 F_{E_{ji}}=\frac{u_jx_i(u)}{h(u)}
\]
are positive on $D$ and have eigenvalue $1/(n+1)$.
Lemma~\ref{lem:positive} makes them proportional, with positive
ratio $a$. Odd extension yields $F_{E_{ij}-aE_{ji}}=0$ on the whole
sphere. Lemma~\ref{lem:regression} makes this matrix an infinitesimal
automorphism, and skew-symmetry forces $a=1$.
We obtain all rotations in the $(i,j)$ plane.
\end{proof}

\begin{corollary}[Unconditional fixed bodies]\label{lem:unconditional}
A fixed body in inertia position invariant under all coordinate
hyperplane reflections is a ball.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:tworeflections} gives every coordinate-plane rotation;
these generate $SO(n)$.
\end{proof}

\section{The canonical rotation subspace}
\begin{proposition}[An independent large rotation block]\label{prop:largeblock}
Suppose $n\ge26$ and $K$ satisfies \eqref{eq:fixed}, in inertia position.
Then $K$ is a ball, or there is a subspace $V$ of dimension $p>n/2$
such that $O(V)\times\{\Id_{V^\perp}\}\subset\Aut(K)$.
\end{proposition}
\begin{proof}
Write $G=\Aut(K)$, $G^0=H$, $d=\dim H$, and
$g(t)=t^2/4-3t/4$. Theorem~\ref{thm:dimension} and
\eqref{eq:gapcrossing} give $d>g(n)$.
Decompose the orthogonal $H$-representation into real irreducible
subspaces of dimensions $p_1,\ldots,p_s$. Faithfulness gives
\[
 d\le\sum_i\frac{p_i(p_i-1)}2.
\]
Suppose first that $p=\max p_i>n/2$, and put $q=n-p$.
The image $L$ of $H$ on this subspace $V$ is connected and irreducible,
and
\[
 \dim L\ge d-\frac{q(q-1)}2>g(p),\qquad
 g(n)-\frac{q(q-1)}2-g(p)=\frac{q(2p-q-1)}4\ge0.
\]
Here $p\ge14$, so Lemma~\ref{lem:groupgap} gives either
$L=SO(p)$ or $p=2m$ and $SU(m)\subset L\subset U(m)$.
In the first case the simple Lie algebra $\mathfrak{so}(p)$ lifts
to a simple ideal of $\mathfrak h$; in the second case the same is
true of $\mathfrak{su}(m)$. To see the lifting assertion, split a compact
Lie algebra into its center and simple ideals; a simple ideal in a
quotient is the isomorphic image of one of these simple ideals.
In the orthogonal case its action on $V^\perp$ must be zero, since
a nonzero homomorphism would be injective but
$\dim\mathfrak{so}(p)>\dim\mathfrak{so}(q)$.
In the unitary case its action on $V^\perp$ is zero by
Lemma~\ref{lem:smallrep}, because $m\ge7$ and $q<p=2m$.
Thus a group transitive on the sphere in $V$ acts independently of
$V^\perp$. Its vector orbits are the $O(V)$-orbits, so membership in
$K$ is invariant under independent $O(V)$ rotations.

It remains to treat $p_i\le n/2$ for every $i$.
The convex function $a\mapsto a(a-1)/2$ maximizes the displayed sum
by making the allowed integer parts as unequal as possible.
If $n=2m+1$, the maximum is $m(m-1)<g(n)$.
If $n=2m$ and all $p_i\le m-1$, the maximum is
$(m-1)(m-2)+1<g(n)$.
If one part equals $m$ and its complement is reducible, the maximum
is $(m-1)^2<g(2m)$. These inequalities hold for $m\ge13$.
Hence the only remaining possibility is $n=2m$, $m\ge13$, with two
irreducible $m$-dimensional subspaces.
If either projection of $H\subset SO(m)\times SO(m)$ is proper,
Lemma~\ref{lem:properdimension} gives $d\le(m-1)^2<g(2m)$.
If both projections are onto, simplicity and the Lie-algebra form of
Goursat's lemma give either a graph of an automorphism of
$\mathfrak{so}(m)$, or the full direct sum. The graph has dimension
$m(m-1)/2<g(2m)$ and is impossible. The full direct sum yields two
independent rotation blocks, hence all coordinate reflections in an
adapted basis. Lemma~\ref{lem:unconditional} makes $K$ a ball.
\end{proof}

\begin{theorem}[Canonical rotation normal form]\label{thm:canonical}
Let $n\ge26$ and suppose $K$ is a nonball fixed body in inertia position.
Let $W$ be the span of the normals of all hyperplane reflections
preserving $K$, and let $H_*=W^\perp$. Then
\begin{equation}\label{eq:canonical}
 p:=\dim W>n/2,\qquad k:=\dim H_*=n-p\ge2,\qquad
 G=O(W)\times G_*,
\end{equation}
where $G=\Aut(K)$, $G_*\subset O(H_*)$ contains $-\Id_{H_*}$ and
contains no hyperplane reflection. In particular $W$ is $G$-invariant.
There are an origin-symmetric convex body $D\subset H_*$ and an even
concave function $r:D\to[0,\infty)$, positive on its interior, such that
\begin{equation}\label{eq:profile}
 K=\{(y,z)\in W\oplus H_*:z\in D,\ |y|\le r(z)\}.
\end{equation}
The function $r$ is continuous on $D$ and vanishes on $\partial D$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:largeblock} supplies an independent rotation
subspace $E$ of dimension greater than $n/2$.
We show that any additional reflection normal $v\notin E$ enlarges it.
Choose a unit vector $e\in E\cap v^\perp$; this is possible since
$\dim E\ge2$. The reflections with normals $e$ and $v$ preserve $K$.
Lemma~\ref{lem:tworeflections} gives the plane rotation generator
$e\wedge v$. Subtracting the generator $e\wedge P_Ev$ already in
$\mathfrak{so}(E)$ gives $e\wedge P_{E^\perp}v$.
Brackets with $\mathfrak{so}(E)$ generate
$\mathfrak{so}(E\oplus\R P_{E^\perp}v)$.
The existing reflection with normal $e$ then supplies the full
independent orthogonal group of this enlarged subspace.
Iterating over a finite spanning set of reflection normals proves
$O(W)\times\{\Id\}\subset G$.

Conjugation carries a preserving reflection to a preserving reflection,
so $G$ preserves $W$ and $H_*$. Cancelling the $O(W)$ component of each
$g\in G$ proves the direct-product assertion. Central symmetry gives
$-\Id_{H_*}\in G_*$. A reflection in $G_*$ would have a normal both in
$H_*$ and in $W$, which is impossible. If $k=1$, then
$-\Id_{H_*}$ is just such a reflection. If $k=0$, invariance under
$O(n)$ makes $K$ a ball. Thus $k\ge2$.

Independent $O(W)$ invariance makes every fiber a centered ball.
Convexity of $K$ gives concavity of its radius $r$, and central
symmetry gives evenness. Interior continuity follows from concavity.
At a boundary point of $D$ the fiber lies in a supporting face of $K$;
strict convexity of $K$ forces its radius to vanish. Compactness of $K$
then gives continuity at those boundary points as well.
\end{proof}

\begin{corollary}\label{cor:irreducible}
For $n\ge26$, if the full automorphism group of a fixed body is
irreducible, the body is an ellipsoid.
\end{corollary}
\begin{proof}
In inertia position, Theorem~\ref{thm:canonical} would otherwise
give a proper, nonzero invariant subspace $W$.
\end{proof}

\section{The complementary action and the two-thirds bound}
We say that a compact connected group $H\subset SO(k)$ has an
\emph{independent sphere-transitive subspace} if there is an orthogonal
decomposition $\R^k=E\oplus E^\perp$, with $\dim E\ge2$, and a
subgroup of $H$ fixing $E^\perp$ pointwise and transitive on the
unit sphere of $E$.

\begin{lemma}\label{lem:noblock}
Suppose $H\subset SO(k)$ is closed and connected and has no independent
sphere-transitive subspace.
If $k\ge10$, then $\dim H\le g(k)$.
If $k=9$, then $\dim H\le9$.
\end{lemma}
\begin{proof}
First suppose $k\ge10$ and, for a contradiction, $d_H:=\dim H>g(k)$.
Decompose its real representation into irreducible summands of
dimensions $p_i$, and put $p=\max p_i$.
Faithfulness gives $d_H\le\sum_i p_i(p_i-1)/2$.

If every $p_i\le k/2$, the elementary partition estimate used in
Proposition~\ref{prop:largeblock} leaves only $k=2m$ and two
$m$-dimensional summands. This estimate holds already for $m\ge5$:
for odd $k=2m+1$ the maximum is $m(m-1)<g(k)$;
for even $k=2m$, partitions without two irreducible halves have
sum at most $\max\{(m-1)^2,(m-1)(m-2)+1\}<g(k)$.
If either projection of $H\subset SO(m)\times SO(m)$ is proper,
Lemma~\ref{lem:properdimension} gives
$d_H\le(m-1)^2<g(2m)$.
If both are onto, simplicity of $\mathfrak{so}(m)$ and Goursat's
lemma give a graph or the full direct sum. The graph is too small;
the direct sum supplies an independent sphere-transitive subspace.

We may therefore assume $p>k/2$, and put $q=k-p<p$.
The image $L$ on this irreducible summand satisfies
\begin{equation}\label{eq:projectedgap}
 \dim L\ge d_H-\frac{q(q-1)}2
 >g(p)+\frac{q(2p-q-1)}4.
\end{equation}
If $p\ge10$, Lemma~\ref{lem:groupgap} gives $SO(p)$ or a group
containing $SU(p/2)$. Lift the corresponding simple ideal to
$\mathfrak h$. In the orthogonal case its action on the $q$-dimensional
complement is zero by the dimension comparison with $\mathfrak{so}(q)$.
In the unitary case it is zero by Lemma~\ref{lem:smallrep}.
This gives an independent sphere-transitive action, a contradiction.

The remaining possibilities have $6\le p\le9$.
For $p=6$, \eqref{eq:projectedgap} and Lemma~\ref{lem:smallgroups}
give $SO(6)$ or a group containing $SU(3)$; the corresponding simple
factor has no nontrivial representation on a complement of dimension
$q<6$. For $p=7$, the alternatives are $SO(7)$ and $G_2$, and the
same argument applies since their smallest nontrivial real
representations have dimension seven.
For $p=9$, Lemma~\ref{lem:smallgroups} forces $L=SO(9)$.
For $p=8$, we have $q\ge2$ because $k\ge10$.
If $q=2$ or $3$, \eqref{eq:projectedgap} gives
$\dim L>16$ or $\dim L>19$, respectively; hence
$L=Spin(7)$ or $SO(8)$.
Their relevant simple ideals act trivially on the complement.
If $q\ge4$, the same bound gives $\dim L>21$, so $L=SO(8)$.
Every case again gives the forbidden independent action.
This proves the assertion for $k\ge10$.

Now let $k=9$ and suppose $d_H\ge10$.
If the action is irreducible, Lemma~\ref{lem:smallgroups} gives $SO(9)$.
Otherwise let $p$ be the largest irreducible dimension.
For $p=8$, the complement is one dimensional, and the image has
dimension at least ten; every group in the corresponding row of Lemma~\ref{lem:smallgroups}
is sphere-transitive, acting independently of that complement.
For $p=7$, the image has dimension at least nine, and its $G_2$ or
$SO(7)$ simple factor acts trivially on the two-dimensional complement.
For $p=6$, the image has dimension at least seven, and its $SU(3)$
or $SO(6)$ simple factor acts trivially on the three-dimensional
complement. For $p=5$, the image has dimension at least four, and
must be $SO(5)$; it cannot act nontrivially on a four-dimensional
complement. All these cases are impossible.

Finally suppose every irreducible summand has dimension at most four.
The only partitions whose ambient block algebra has dimension at
least ten are $4+4+1$ and $4+3+2$.
For $4+3+2$, dimension at least ten forces the full block algebra,
giving an independent action.
For $4+4+1$, if one projection to $\mathfrak{so}(4)$ is proper,
its dimension is at most four. Dimension at least ten therefore
forces a full product of a four-dimensional projection and the other
$\mathfrak{so}(4)$.
If both projections are onto, use
$\mathfrak{so}(4)=\mathfrak{su}(2)\oplus\mathfrak{su}(2)$.
Its quotients have dimensions $0,3,6$, so a subdirect product of two
copies has dimension $12,9$, or $6$.
Dimension at least ten forces dimension twelve and the full product.
Again an independent sphere-transitive action is present.
This proves $\dim H\le9$.
\end{proof}

\begin{proposition}\label{prop:twothirds}
For a nonball fixed body in inertia position with $n\ge26$, the
canonical rotation subspace in Theorem~\ref{thm:canonical} has
\begin{equation}\label{eq:twothirds}
 p\ge\lceil2n/3\rceil,\qquad
 p\ge19\quad\hbox{when }n=27.
\end{equation}
\end{proposition}
\begin{proof}
Set $H=G_*^0\subset SO(k)$. It has no independent sphere-transitive
subspace. Indeed, such a subgroup has exactly the same point orbits
as the independent orthogonal group on that subspace; invariance
of the profile body under it would give a hyperplane reflection in
$G_*$, contrary to Theorem~\ref{thm:canonical}.

If $k\le8$, then $p=n-k\ge n-8\ge2n/3$.
If $k\ge9$, Lemma~\ref{lem:noblock} gives
$\dim G_*\le g(k)$, including $k=9$ since $9<g(9)$.
Consequently
\begin{align}
 d-D(n)
 &\le\frac{p(p-1)}2+g(n-p)-D(n)\notag\\
 &=\frac{75p^2-50np-n^2+25p+23n+24}{100}.
 \label{eq:twothirdspolynomial}
\end{align}
The last polynomial is increasing in $p$ for $p>n/2$.
At $p=(2n-1)/3$ its value is
$-(n-24)(n+1)/100<0$.
Since Theorem~\ref{thm:dimension} gives $d>D(n)$, we have
$p>(2n-1)/3$. Integrality gives $p\ge\lceil2n/3\rceil$.
If $n=27$ and $p=18$, then $k=9$ and
$d\le18\cdot17/2+9=162$, whereas $D(27)=4071/25>162$.
Thus $p\ge19$ in that dimension.
\end{proof}
\section{Dimension-free curvature of a centroid support norm}
For an even random vector $X$ with a full-dimensional log-concave
density and covariance $\Sigma$, write
$N_X(u)=\E|\ip uX|$.

\begin{lemma}[The planar uniform case]\label{lem:planarcurvature}
If $C$ is a symmetric planar convex body and $X$ is uniform on $C$,
then
\[
 u\longmapsto \frac12N_X(u)^2-\frac{77}{400}u^{\mathsf T}\Sigma u
 \quad\hbox{is convex}.
\]
Equivalently, $D^2(N_X^2/2)\succeq(77/200)\Sigma$ away from zero.
\end{lemma}
\begin{proof}
The assertion is affine invariant, so take $\Sigma=\tau\Id$.
At a unit vector $u$ and an orthogonal unit vector $v$, put
$h=N_X(u)$, $a=DN_X(u)[v]$, $b=\rho_C(v)$, and $V_C=|C|$.
Slicing gives
\[
 q:=hD^2N_X(u)[v,v]=\frac{4hb^3}{3V_C}.
\]
Berwald's inequality~\cite{Berwald} on the half-body
$C\cap\{\ip ux\ge0\}$, in dimension two with exponents one and two,
gives $3h\ge\sqrt{6\tau}$, so $h^2\ge2\tau/3$.
Every even unimodal one-dimensional law is a mixture of uniform laws
on centered intervals. Consequently, for such a law of variance
$\tau$ its mean absolute value is at most $\sqrt{3\tau}/2$.
Applying this to all marginals of $C$ gives
\[
 h^2+a^2=|\nabla N_X(u)|^2\le3\tau/4.
\]
Indeed $|N_X(w)|\le\sqrt{3\tau}/2$ on the unit circle, and every
gradient is a point of the corresponding support body.
The same uniform-mixture representation, for a marginal supported
on $[-H,H]$, gives $\tau\le H^2/3$. Hence every support value of $C$
is at least $\sqrt{3\tau}$, and $b^2\ge3\tau$.
The density of $\ip uX$ is maximal at zero, where it equals $2b/V_C$.
Thus the density of $|\ip uX|$ is at most $4b/V_C$.
A nonnegative variable with density at most $M$ has mean at least
$1/(2M)$, by integrating $\mathbb P(Y>t)\ge(1-Mt)_+$.
It follows that $h\ge V_C/(8b)$, and therefore $q\ge b^2/6\ge\tau/2$.

In the basis $(u,v)$, the Hessian of $N_X^2/2$ is
\[
 \begin{pmatrix}h^2&ha\\ha&a^2+q\end{pmatrix}.
\]
Subtract $t\tau\Id$, with $t=77/200$.
Its first principal minor is positive since $h^2\ge2\tau/3$.
Writing its determinant as
\[
 (h^2-t\tau)q-t\tau(h^2+a^2)+t^2\tau^2,
\]
and using $q\ge\tau/2$ and $h^2+a^2\le3\tau/4$, bounds it below by
\[
 \tau^2\left(\frac13-\frac54t+t^2\right)
 =\frac{37\tau^2}{120000}>0.
\]
This proves the Hessian bound; continuity and homogeneity extend the
convexity assertion through the origin.
\end{proof}

\begin{theorem}[A universal curvature constant]\label{thm:curvature}
For every even full-dimensional log-concave random vector $X$,
\begin{equation}\label{eq:curvature}
 u\longmapsto \frac12N_X(u)^2-
 \frac\gamma2u^{\mathsf T}\Sigma u\quad\hbox{is convex},
 \qquad \gamma=\frac{77\,6^{4/3}}{4800}>\frac{87}{500}.
\end{equation}
\end{theorem}
\begin{proof}
First let $g$ be an even planar log-concave probability density and
$g_0=g(0)$. Define the Ball bodies $C_j$, for $j=2,3,4$, by
\[
 \rho_{C_j}(\theta)^j=\frac j{g_0}
 \int_0^\infty s^{j-1}g(s\theta)\dd s.
\]
Ball's convexity theorem makes $C=C_3$ a symmetric convex body;
see \cite{Ball} and the normalization in \cite[Section~2.2]{DT}.
For completeness the moment comparisons used below can be seen
directly on a ray. Put $f(s)=g(s\theta)/g_0$. It is nonincreasing,
log-concave, and takes values in $[0,1]$ with $f(0)=1$.
Writing $f$ by its level sets shows that $\rho_{C_j}$ is the
$L^j(0,1)$ norm of their lengths. Thus $\rho_{C_3}\ge\rho_{C_2}$.
Match $\int s^2f(s)\dd s$ with $\int s^2e^{-as}\dd s$.
Concavity of $\log f(s)+as$, starting from zero, implies that
$f-e^{-as}$ has at most one sign change, from positive to negative.
Equality of the second weighted moments then gives
$\int s^3f\le\int s^3e^{-as}$, and hence
\begin{equation}\label{eq:raycomparison}
 \rho_{C_4}^4\le M\rho_{C_3}^4,
 \qquad M=\frac{24}{6^{4/3}}.
\end{equation}
Polar integration gives
\[
 g_0|C_2|=1,\qquad \alpha:=g_0|C|\ge1,\qquad
 N_g=\alpha N_C,\qquad \Sigma_g\preceq\alpha M\Sigma_C.
\]
Lemma~\ref{lem:planarcurvature} implies
\[
 D^2(N_g^2/2)\succeq\alpha^2\frac{77}{200}\Sigma_C
 \succeq\frac{77\alpha}{200M}\Sigma_g
 \succeq\gamma\Sigma_g.
\]
These statements can equivalently be read as convexity statements,
so they require no additional smoothness of $g$.
For arbitrary dimension, restrict the proposed convex function to
any two-dimensional linear subspace and use the corresponding
log-concave marginal of $X$ \cite{BL}. Every affine line lies in such a subspace,
so convexity follows. The one-dimensional case follows either directly
or by adjoining an independent even log-concave coordinate.
Finally $6^4>(8352/770)^3$ proves the displayed strict rational bound.
\end{proof}

\begin{corollary}[An upper Fisher bound for a fixed body]\label{cor:fisherupper}
For a fixed body in inertia position, set
\[
 \Phi(x)=\tfrac12\|x\|_K^2,\qquad
 \nu_\Phi(\dd x)=\frac{e^{-\Phi(x)}\dd x}{\int e^{-\Phi}},\qquad
 J_\Phi=\E_{\nu_\Phi}\nabla\Phi\nabla\Phi^{\mathsf T}.
\]
Then
\begin{equation}\label{eq:fisherupper}
 J_\Phi=\E_{\nu_\Phi}D^2\Phi
 =n\int\frac{u u^{\mathsf T}}{h(u)^2}\mu(\dd u)
 \preceq\frac{c^2}{\gamma\tau}\Id.
\end{equation}
\end{corollary}
\begin{proof}
The convex conjugate of $\Phi$ is $\Psi=h^2/2$.
Since $N_U=ch$, Theorem~\ref{thm:curvature} gives
$D^2\Psi\succeq\gamma\tau c^{-2}\Id$.
Convex duality therefore gives $D^2\Phi\preceq c^2/(\gamma\tau)\Id$.
Integration by parts proves the first equality in
\eqref{eq:fisherupper}. It is justified by the Gaussian radial tails
and the globally Lipschitz gradient of $\Phi$; the origin is a null set.
For the middle equality write $x=t x(u)$ in cone coordinates.
Then $\nabla\Phi(t x(u))=t u/h(u)$, and the radial density is
proportional to $t^{n-1}e^{-t^2/2}$, whose second moment is $n$.
\end{proof}

\section{Regression with log-concave survival}
\begin{lemma}[Clipped linear regression]\label{lem:clip}
Let $Z>0$ almost surely have an absolutely continuous distribution,
log-concave survival function, and finite second moment.
For every $t\ge0$,
\begin{equation}\label{eq:clip}
 \inf_{\lambda\in\R}\E(\min(Z,t)-\lambda Z)^2
       \le\frac1{14}\E Z^2.
\end{equation}
If $g:[0,\infty)\to[0,\infty)$ is increasing, concave,
$L$-Lipschitz, and $g(0)=0$, then
\begin{equation}\label{eq:concaveregression}
 \inf_{\lambda\in\R}\E(g(Z)-\lambda Z)^2
       \le\frac{L^2}{14}\E Z^2.
\end{equation}
\end{lemma}
\begin{proof}
The clipping assertion is immediate for $t=0$ or
$s:=\mathbb P(Z>t)=0$. Otherwise define
\[
 m=\E[Z-t\mid Z>t],\quad
 q=\frac{\E[(Z-t)^2\mid Z>t]}{m^2},\quad
 r=t/m,\quad x=r/q,\quad v=\frac{\E Z^2}{qsm^2}.
\]
The residual survival $T$ is log-concave with $T(0)=1$,
hence $T(a+b)\le T(a)T(b)$.
Integrating proves
$\E[(Z-t)^2\mid Z>t]\le2m^2$, so $1\le q\le2$.
Write $S(z)=\mathbb P(Z>z)$ and let
$h_t=-(\log S)'_+(t)$ be its right hazard.
Since $s>0$, $t$ is before the upper endpoint of the support.
One-sided derivatives suffice; no differentiability of the hazard
is assumed. The increasing-hazard property gives
$m\le1/h_t$, and hence $h_t\le1/m$.
If $h_t=0$, the latter inequality holds directly and the reciprocal
bound is interpreted as $m\le+\infty$.
For $0\le z\le t$ it follows that
\[
 S(z)\le\min\{1,s e^{(t-z)/m}\}.
\]
In particular $s\ge e^{-r}$.
Put $a=r+\log s\in[0,r]$.
The displayed upper survival is that of $m(a+\xi)$ up to $t$,
where $\xi$ is a mean-one exponential variable.
The actual tail contributes $sm^2(2r+q)$ to the second moment,
whereas this shifted exponential contributes $sm^2(2r+2)$.
Thus
\[
 \E Z^2\le m^2\{a^2+2a+2-(2-q)s\}.
\]
Since $a\mapsto(a^2+2a+2)e^{-a}$ has derivative $-a^2e^{-a}$,
we obtain
\begin{equation}\label{eq:vbound}
 v\le1+\frac{2(e^r-1)}q\le e^{2x}.
\end{equation}
The last step uses that $(e^{qx}-1)/q$ is increasing in $q>0$.

Orthogonal projection onto the span of $Z$, using $D=(Z-t)_+$,
gives the exact identity
\begin{equation}\label{eq:clipratio}
 \frac{\inf_\lambda\E(\min(Z,t)-\lambda Z)^2}{\E Z^2}
   =\frac1v-\frac{(1+x)^2}{v^2}.
\end{equation}
If $x\ge1$, its maximum over $v>0$ is at most $1/16<1/14$.
If $0\le x\le1$, then
$e^{2x}<2(1+x)^2$, since the ratio $e^{2x}/(1+x)^2$ is increasing
and $e^2<8$.
The right side of \eqref{eq:clipratio} is increasing for
$0<v\le2(1+x)^2$.
By \eqref{eq:vbound} it is therefore at most
\[
 e^{-2x}-(1+x)^2e^{-4x}<\frac1{14}.
\]
The last strict inequality follows, with $y=2x$, from
\begin{equation}\label{eq:expclipcertificate}
 e^{2y}-14e^y+\frac72(y+2)^2>0\qquad(y\ge0).
\end{equation}
Appendix~\ref{app:IFRcertificate} gives an exact positive polynomial
certificate for this elementary inequality.

Finally represent
\[
 g(y)=b y+\int_0^\infty\min(y,t)\,\xi(\dd t),
 \qquad b\ge0,\quad \xi\ge0,\quad b+\xi((0,\infty))\le L.
\]
This is the Stieltjes representation of the decreasing derivative
of $g$. Project orthogonally off the span of $Z$ and apply
Minkowski's inequality to the integral. The linear term vanishes,
and \eqref{eq:clip} gives \eqref{eq:concaveregression}.
\end{proof}
\begin{corollary}\label{cor:oddregression}
If $B$ has an even log-concave density and $g$ is odd, increasing,
concave on $[0,\infty)$, and $L$-Lipschitz, then
\[
 \inf_\lambda\E(g(B)-\lambda B)^2\le\frac{L^2}{14}\E B^2.
\]
\end{corollary}
\begin{proof}
The survival function of $|B|$ is log-concave, as in
Lemma~\ref{lem:exponential}; apply Lemma~\ref{lem:clip} to $|B|$.
\end{proof}

\section{Weighted concentration of the radius of a rotation block}
Suppose an origin-symmetric convex body has the form
\eqref{eq:profile}, with $p\ge2$, $k\ge1$, and $n=p+k$.
For $U=(Y,Z)$ uniform on it write
$Y=R\theta$, where $\theta$ is independent and uniform on
$\mathbb S^{p-1}$.

\begin{lemma}\label{lem:weightedradius}
For $B=\ip bZ$, $b\ne0$, define the tilted expectation
$\E_w F=\E[B^2F]/\E B^2$, and put $R_*=\E_w R$.
Then
\begin{equation}\label{eq:radiusvariance}
 \frac{\operatorname{Var}_w R}{R_*^2}
 \le\varepsilon^2:=\frac{k+3}{p(n+4)}.
\end{equation}
Also the law of $B$ under the different tilt
$\E_2F=\E[R^2F]/\E R^2$ has an even log-concave density.
\end{lemma}
\begin{proof}
The joint density of $(R,Z)$ is proportional to
$s^{p-1}\mathbf1_{\{0<s\le r(z)\}}$. Set
\[
 m(s)=\int_{\{z:r(z)\ge s\}}\ip bz^2\dd z.
\]
This function is $1/(k+2)$-concave on its support. Indeed lift to the
convex sets
\[
 E_s=\{(z,t_1,t_2):r(z)\ge s,\ t_1,t_2\ge0,
                  \ t_1+t_2\le\ip bz\}.
\]
Central symmetry and the area of the triangular fiber give
$m(s)=4|E_s|$; convexity of the joint set with coordinate $s$ and
Brunn--Minkowski prove the concavity assertion.
The normalized Mellin theorem
\cite[Proposition~3.2]{FLM} says that
\[
 a\longmapsto \frac{\int_0^\infty s^{a-1}m(s)\dd s}
                         {\mathrm B(a,k+3)}
 \quad\hbox{is log-concave on }(0,\infty).
\]
At $a=p,p+1,p+2$ this yields
\[
 \frac{\E_w R^2}{(\E_w R)^2}
 \le\frac{\mathrm B(p+2,k+3)\mathrm B(p,k+3)}
          {\mathrm B(p+1,k+3)^2}
 =\frac{(p+1)(n+3)}{p(n+4)}=1+\varepsilon^2.
\]
For the second assertion, the $R^2$-tilted joint density is proportional
to $s^{p+1}$ on the convex set $\{(s,z):0<s\le r(z)\}$.
It is log-concave. Integration in $s$ and then projection onto $B$
preserve log-concavity by Pr\'ekopa's theorem; see \cite{BL}. The evenness follows
from $r(z)=r(-z)$.
\end{proof}

\section{Cross-block regression and a quantitative rigidity criterion}
For $p\ge2$ define
\begin{equation}\label{eq:betadelta}
 \beta_p=\E_{\mathbb S^{p-1}}|\theta_1|
 =\frac{\Gamma(p/2)}{\sqrt\pi\,\Gamma((p+1)/2)},\qquad
 \Delta_{n,p,k}=\left(\varepsilon+
                 \sqrt{\frac{1+\varepsilon^2}{14}}\right)^2,
 \quad \varepsilon^2=\frac{k+3}{p(n+4)}.
\end{equation}

\begin{theorem}[Necessary condition for a proper rotation block]
\label{thm:criterion}
Suppose $K$ is a fixed body in inertia position, $\R^n=W\oplus H_*$
is preserved by its full automorphism group, and
$O(W)\times\{\Id\}\subset\Aut(K)$. If $p=\dim W\ge2$,
$k=\dim H_*\ge1$, then
\begin{equation}\label{eq:criterion}
 \Delta_{n,p,k}(n+2)\beta_p^2\ge\gamma.
\end{equation}
In particular, strict failure of this inequality excludes such a
proper invariant rotation block.
\end{theorem}
\begin{proof}
For a $p$-by-$k$ matrix $M$ put
\[
 A_M=\begin{pmatrix}0&M\\-M^{\mathsf T}&0\end{pmatrix},\qquad
 \mathcal R_\times=\{F_{A_M}:M\in\R^{p\times k}\}.
\]
Every infinitesimal automorphism preserves $W$, so
Lemma~\ref{lem:regression} makes $M\mapsto F_{A_M}$ injective.
Thus $\dim\mathcal R_\times=pk$.
These functions have eigenvalue $1/(n+1)$ and are orthogonal to
all boundary quadratics by Lemma~\ref{lem:orthogonal}.
They belong to the first spherical harmonic in the $W$ variable:
equivariance makes $x_W(u)$ parallel to $u_W$, and $x_{H_*}(u)$ and
$h(u)$ depend on $u_W$ only through $|u_W|$.

Fix a row $u=(a\eta,b)$ with $a=|u_W|$ and $\eta\in\mathbb S^{p-1}$.
For a source point $x=(R\theta,Z)$ let $B=\ip bZ$ and define
\[
 \psi_p(A,B)=\E_\theta\bigl[\theta_1|A\theta_1+B|\bigr].
\]
The first $W$ harmonic of $|\ip ux|$ is
$f_u(x)=p\psi_p(aR,B)\ip\eta\theta$.
For $A>0$, direct integration in the first spherical coordinate gives
\[
 \partial_B\psi_p(A,B)=\beta_p
       \left(1-\frac{B^2}{A^2}\right)_+^{(p-1)/2},\qquad
 \psi_p(A,0)=0.
\]
Indeed, the density of $\theta_1$ is
$c_p(1-t^2)^{(p-3)/2}$ on $(-1,1)$, where
$c_p=\Gamma(p/2)/(\sqrt\pi\,\Gamma((p-1)/2))$.
For $0<B<A$,
\[
 \partial_B\psi_p(A,B)
 =2c_p\int_{B/A}^1 t(1-t^2)^{(p-3)/2}\dd t
 =\frac{2c_p}{p-1}(1-B^2/A^2)^{(p-1)/2}.
\]
Here $2c_p/(p-1)=\beta_p$; for $B\ge A$ the derivative is zero.
Symmetry gives the formula at negative $B$ as well.
Hence $B\mapsto\psi_p(A,B)$ is odd, increasing, concave for $B\ge0$,
and $\beta_p$-Lipschitz. Also $\psi_p$ is one-homogeneous in $(A,B)$.
The case $a=0$ has vanishing first harmonic and needs no estimate;
the case $b=0$ likewise vanishes. Assume both are nonzero.

Use $R_*$ from Lemma~\ref{lem:weightedradius} and write
$\sigma^2=\operatorname{Var}_w(R)/R_*^2\le\varepsilon^2$.
Homogeneity and Lipschitz continuity give
\begin{equation}\label{eq:radialreplacement}
 \left|\psi_p(aR,B)-\frac R{R_*}\psi_p(aR_*,B)\right|
 \le\beta_p|B|\left|1-\frac R{R_*}\right|.
\end{equation}
Apply Corollary~\ref{cor:oddregression} to
$g(B)=\psi_p(aR_*,B)$ under the $R^2$ tilt; its density is even
and log-concave by Lemma~\ref{lem:weightedradius}.
Choose a scalar $\ell$ attaining the best linear regression of $g(B)$
under that $R^2$-tilted law. Then
\begin{align*}
 \E\left[\left(\frac R{R_*}\bigl(g(B)-\ell B\bigr)\right)^2\right]
 &\le\frac{\beta_p^2}{14R_*^2}\E[R^2B^2]\\
 &=\frac{\beta_p^2(1+\sigma^2)}{14}\E B^2.
\end{align*}
In the last equality we used the different, $B^2$-tilted law to write
$\E[R^2B^2]/R_*^2=(1+\sigma^2)\E B^2$.
Also \eqref{eq:radialreplacement} gives
\[
 \E\left[\left(\psi_p(aR,B)-\frac R{R_*}g(B)\right)^2\right]
 \le\beta_p^2\sigma^2\E B^2.
\]
Minkowski's inequality, with the trial coefficient
$\lambda=\ell/R_*$, now gives
\begin{equation}\label{eq:crossregression}
 \inf_\lambda\E\left[\bigl(\psi_p(aR,B)-\lambda RB\bigr)^2\right]
 \le\beta_p^2\E B^2
     \left(\sigma+\sqrt{\frac{1+\sigma^2}{14}}\right)^2
 \le\beta_p^2\tau|b|^2\Delta_{n,p,k}.
\end{equation}
Angular integration multiplies this error by $p$, since
$\E_\theta\ip\eta\theta^2=1/p$.
Thus the homogeneous degree-one function $f_u$ has a quadratic
approximant proportional to
$P_u(x)=\ip\eta Y\ip bZ$, with uniform-interior squared error at most
$p\beta_p^2\tau|b|^2\Delta_{n,p,k}$.

We transfer the optimal regression to the boundary carefully.
For any degree-one $f$ and degree-two $P$, put $a_j=(n+j)/n$.
Formula~\eqref{eq:transfer} gives
\begin{align*}
 \inf_\lambda\int(f(x(v))-\lambda P(x(v)))^2\dd\mu(v)
 &=a_2\E f(U)^2-\frac{a_3^2}{a_4}
              \frac{(\E f(U)P(U))^2}{\E P(U)^2}\\
 &\le a_2\inf_\lambda\E(f(U)-\lambda P(U))^2,
\end{align*}
because $a_3^2/a_4-a_2=1/[n(n+4)]>0$.
The cone measure is invariant under independent $O(W)$ rotations.
Moreover $x_W(v)$ is a positive multiple of $v_W$ whenever $v_W\ne0$:
equivariance gives parallelism, and strict convexity and reflection
symmetry give the sign. Thus the $W$ directions of the boundary point
and its normal coincide outside a null set.
Conditional on the rotation-invariant coordinates, this direction
is uniform. Consequently the first-harmonic projection is orthogonal
on $L^2(\mu)$ as well as for the interior law.
All other $W$ harmonics in a row of $Q$ are orthogonal to
$\mathcal R_\times$.

Let $e_1,\ldots,e_{pk}$ be an orthonormal basis of $\mathcal R_\times$.
Subtract the optimal boundary quadratic above from the first-harmonic
part of each row of $Q$. Bessel's inequality, the kernel normalization
\eqref{eq:kernel}, and \eqref{eq:crossregression} yield
\[
 \frac{1}{(n+1)^2}\sum_j e_j(u)^2
 \le \frac{n(n+2)p\beta_p^2\tau\Delta_{n,p,k}}
               {(n+1)^2c^2}\frac{|u_{H_*}|^2}{h(u)^2}.
\]
Integrate in $u$ and use the exact identity
\[
 \int\frac{|u_{H_*}|^2}{h(u)^2}\mu(\dd u)
 =\frac1n\tr(P_{H_*}J_\Phi P_{H_*}).
\]
Then apply \eqref{eq:fisherupper}:
\begin{align*}
 \frac{pk}{(n+1)^2}
 &\le\frac{(n+2)p\beta_p^2\tau\Delta_{n,p,k}}
                {(n+1)^2c^2}\tr(P_{H_*}J_\Phi P_{H_*})\\
 &\le\frac{(n+2)p\beta_p^2 k\Delta_{n,p,k}}
                {(n+1)^2\gamma}.
\end{align*}
Cancelling the positive factors proves \eqref{eq:criterion}.
No self-adjointness or invariant-probability assertion for $Q$ is used.
\end{proof}

\section{Excluding every proper rotation subspace}\label{sec:closing}
\begin{proposition}\label{prop:closing}
For every $n\ge26$ and every integer $p$ satisfying
\eqref{eq:twothirds}, with $k=n-p\ge2$,
\begin{equation}\label{eq:closing}
 \Delta_{n,p,k}(n+2)\beta_p^2<\frac{87}{500}<\gamma.
\end{equation}
\end{proposition}
\begin{proof}
Both $\beta_p$ and
$\varepsilon^2=(n-p+3)/(p(n+4))$ decrease with $p$.
For $\beta_p$, couple the spherical vectors by normalizing the
same independent standard Gaussian coordinates: the absolute first
coordinate decreases when an extra coordinate is included in the
normalizing Euclidean norm.

First suppose $n\ge32$.
By $p\ge2n/3$,
\[
 \varepsilon^2\le\frac{n+9}{2n(n+4)}
 \le\frac{41}{2304},\qquad
 \varepsilon<\frac{267}{2000},\qquad
 \sqrt{\frac{1+\varepsilon^2}{14}}<\frac{27}{100}.
\]
The first rational function is decreasing for $n>0$.
Log-convexity of the Gamma function gives
$\Gamma(p/2)^2\le
\Gamma((p-1)/2)\Gamma((p+1)/2)$, hence
$\beta_p^2\le2/[\pi(p-1)]$.
Since $(n+2)/(2n/3-1)$ is decreasing,
\[
 (n+2)\beta_p^2
 \le\frac{2(n+2)}{\pi(2n/3-1)}
 \le\frac{204}{61\pi}<\frac{16}{15};
\]
the last comparison follows already from $\pi>157/50$.
Consequently
\[
 \Delta_{n,p,k}(n+2)\beta_p^2
 <\left(\frac{807}{2000}\right)^2\frac{16}{15}
 =\frac{217083}{1250000}<\frac{87}{500}.
\]

For $26\le n\le31$, monotonicity reduces the comparison to the six
pairs in the table. Write $e=\varepsilon^2$.
The fourth column is $10^9\alpha$, where
$\alpha^2>e(1+e)/14$.
The last column gives a strict rational upper bound $U$ for
$\Delta_{n,p,k}(n+2)\beta_p^2$.
Every terminating decimal in this table is exact.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$&$p$&$e$&$10^9\alpha$&$U$\\
\midrule
26&18&$11/540$&38531363&0.173413\\
27&19&$11/589$&36863168&0.164766\\
28&19&$3/152$&37915682&0.173793\\
29&20&$1/55$&36363637&0.165557\\
30&20&$13/680$&37304856&0.173910\\
31&21&$13/735$&35856767&0.166064\\
\bottomrule
\end{tabular}
\end{center}
All entries are certified by rational inequalities.
Here are complete instructions for checking every entry.
For $p=2m+1$ use the exact value
$\beta_p=\binom{2m}{m}/4^m$.
For $p=2m$ use
\[
 \beta_p=\frac{4^m m!(m-1)!}{\pi(2m)!},
 \qquad \pi>\frac{314159}{100000},
\]
to obtain a rational strict upper bound $B_p$ for $\beta_p^2$.
For odd $p$, set $B_p=\beta_p^2$.
Squaring the indicated rational $\alpha$ verifies its claimed bound.
Substitution then gives, in each row,
\[
 (n+2)B_p\left(e+\frac{1+e}{14}+2\alpha\right)<U<\frac{87}{500}.
\]
This proves all six comparisons.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
For $n=1$, the fixed body is a centered interval and $c=1/2=a_1$.
For $2\le n\le25$, apply Proposition~\ref{prop:lowdim}.
Now let $n\ge26$ and put $K$ in inertia position.
If it were not a ball, Theorem~\ref{thm:canonical} would supply its
proper canonical rotation subspace. Proposition~\ref{prop:twothirds}
then gives \eqref{eq:twothirds}.
The necessary condition of Theorem~\ref{thm:criterion} contradicts
Proposition~\ref{prop:closing}.
Thus $K$ is a ball in inertia position and a centered ellipsoid in
its original position.
In every dimension, \eqref{eq:equivariance} gives $c=a_n$.
Conversely, $\Gamma B_2^n=a_nB_2^n$ and affine equivariance show that
every centered ellipsoid satisfies the equation.
\end{proof}

\appendix
\section{Exact scalar certificates}\label{app:certificate}
The two tangent lines used above are
\[
 L_0(y)=\frac{178}{675}y-\frac{2581}{10800},\qquad
 L_{1/26}(y)=\frac{599}{2340}y-\frac{5791}{28080}.
\]
The corresponding joining points are
\[
 r_{0,\pm}=\frac{19\pm\sqrt{178}}6,\qquad
 r_{1/26,\pm}=\frac{18\pm\sqrt{173}}6.
\]
Define
\begin{align*}
 C_0&=\frac{46}{225},&
 S_0(y)&=\frac{2693}{1350}-\frac{481}{225}y,\\
 C_{1/26}&=\frac{128}{585},&
 S_{1/26}(y)&=\frac{2149}{1170}-\frac{151}{65}y.
\end{align*}
Polynomial integration against $e^{-y}\dd y$ gives the exact formula
\begin{equation}\label{eq:exactmajorant}
 \E H_\eta(\xi)=C_\eta+
 S_\eta(r_{\eta,-})e^{-r_{\eta,-}}
 -S_\eta(r_{\eta,+})e^{-r_{\eta,+}}.
\end{equation}
For example, integrate $L_\eta-P_\eta$ between its outer roots;
an antiderivative is $-e^{-y}\sum_{j=0}^4(L_\eta-P_\eta)^{(j)}(y)$.
At a joining point, reduction modulo the quadratic factor in
\eqref{eq:factor0} or \eqref{eq:factor26} gives $S_\eta$ above.

Here is a rational certificate for the needed inequalities. Every
terminating decimal in the table denotes an exact rational number.
The root enclosures follow by substituting their endpoints into the
two quadratic factors.
\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
$\eta$ & interval for $r_{\eta,-}$ & interval for $r_{\eta,+}$
 & upper bound for $\E H_\eta(\xi)$\\
\midrule
$0$ & $[0.9430559893,0.9430559894]$
 & $[5.3902773440,5.3902773441]$ & $0.239634$\\
$1/26$ & $[0.8078422603,0.8078422604]$
 & $[5.1921577396,5.1921577397]$ & $0.257855$\\
\bottomrule
\end{tabular}
\end{center}
To verify the last column entirely with rational arithmetic, put
\[
 T_k(x)=\sum_{j=0}^k\frac{(-x)^j}{j!}.
\]
For $0\le x\le6$, the alternating tail gives
$T_{61}(x)\le e^{-x}\le T_{60}(x)$.
If the root intervals in one row are $[a,b]$ and $[c,d]$, then
$S_\eta(a),S_\eta(c)<0$, and \eqref{eq:exactmajorant} is bounded above by
\begin{equation}\label{eq:rationalcertificate}
 U_\eta:=C_\eta+S_\eta(a)T_{61}(b)-S_\eta(d)T_{60}(c).
\end{equation}
Substitution of the displayed rational endpoints gives, respectively,
\[
 U_0<\frac{239634}{10^6}<\frac6{25},\qquad
 U_{1/26}<\frac{257855}{10^6}<\frac{129}{500}.
\]
These prove \eqref{eq:endpointbounds} without a floating-point
assumption or an unchecked numerical extremum.

\section{A polynomial certificate for the regression bound}
\label{app:IFRcertificate}
The power series of the left side of \eqref{eq:expclipcertificate}
has positive coefficients from degree four onward.
It is therefore bounded below on $[0,\infty)$ by
\[
 P_8(y)=1+2y-\frac32y^2-y^3+\frac{y^4}{12}
       +\frac{3y^5}{20}+\frac{5y^6}{72}
       +\frac{19y^7}{840}+\frac{121y^8}{20160}.
\]
We give a rational positivity certificate for this polynomial.
If $P_8(y)=\sum_{i=0}^8c_i y^i$ and $y=a+(b-a)z$, let
\[
 q_j=(b-a)^j\sum_{i=j}^8 c_i\binom ij a^{i-j},\qquad
 B_\ell=\sum_{j=0}^{\ell}q_j\frac{\binom{\ell}{j}}{\binom8j}.
\]
Then
$P_8(a+(b-a)z)=\sum_{\ell=0}^8B_\ell
 \binom8\ell z^\ell(1-z)^{8-\ell}$.
The minima of these nine coefficients on the indicated intervals are
\begin{center}
\begin{tabular}{@{}cc@{}}
\toprule
$[a,b]$&$\min_\ell B_\ell$\\
\midrule
$[0,1]$&$5587/6720$\\
$[1,5/4]$&$1144539/4194304$\\
$[5/4,3/2]$&$343997/4587520$\\
$[3/2,7/4]$&$81569/573440$\\
$[7/4,2]$&$6081595/4194304$\\
\bottomrule
\end{tabular}
\end{center}
They are all positive, proving positivity on $[0,2]$.
For $y=2+z$, the coefficients of $P_8(2+z)$ in increasing degree are
\[
 \frac{631}{105},\ \frac{8908}{315},\ \frac{4421}{90},\
 \frac{201}{5},\ \frac{677}{36},\ \frac{1003}{180},\
 \frac{127}{120},\ \frac{299}{2520},\ \frac{121}{20160}.
\]
Their positivity proves the assertion for $y\ge2$, and hence
\eqref{eq:expclipcertificate} for every $y\ge0$.

\section*{Declaration on the use of generative AI}
ChatGPT (OpenAI) was used in mathematical exploration and formulation
of arguments, preparation and revision of the manuscript, exact
arithmetic checks, and English-language editing.
The arguments, external inputs, and arithmetic certificates are stated
in the manuscript. The author is responsible for the mathematical
content, citations, and final version.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{Ball}
K.~Ball, \emph{Logarithmically concave functions and sections of convex
sets in $\R^n$}, Studia Math. \textbf{88} (1988), 69--84.
\href{https://doi.org/10.4064/sm-88-1-69-84}{doi:10.4064/sm-88-1-69-84}.

\bibitem{Berwald}
L.~Berwald, \emph{Verallgemeinerung eines Mittelwertsatzes von J.~Favard
f\"ur positive konkave Funktionen}, Acta Math. \textbf{79} (1947), 17--37.

\bibitem{BMS}
I.~Birindelli, E.~Mitidieri and G.~Sweers,
\emph{Existence of the principal eigenvalue for cooperative elliptic
systems in a general domain}, extended preprint, July 23, 1997,
Section~6, Theorems~16--18.
\url{https://www.mi.uni-koeln.de/~gsweers/pdf/bmse.pdf}.

\bibitem{BB}
T.~Bisztriczky and K.~B\"or\"oczky, Jr.,
\emph{About the centroid body and the ellipsoid of inertia},
Mathematika \textbf{48} (2001), 1--13.
\href{https://doi.org/10.1112/S0025579300014327}{doi:10.1112/S0025579300014327}.

\bibitem{BL}
H.~J.~Brascamp and E.~H.~Lieb,
\emph{On extensions of the Brunn--Minkowski and
Pr\'ekopa--Leindler theorems, including inequalities for log concave
functions, and with an application to the diffusion equation},
J. Funct. Anal. \textbf{22} (1976), no.~4, 366--389.
\href{https://doi.org/10.1016/0022-1236(76)90004-5}{doi:10.1016/0022-1236(76)90004-5}.

\bibitem{DT}
N.~Dafnis and A.~Tsolomitis, \emph{Remarks on the relation of log-concave
and contoured distributions in $\R^n$}, J. Geom. Anal. \textbf{34}
(2024), article 188.
\href{https://doi.org/10.1007/s12220-024-01634-5}{doi:10.1007/s12220-024-01634-5}.

\bibitem{FLM}
M.~Fradelizi, J.~Li and M.~Madiman,
\emph{Concentration of information content for convex measures},
Electron. J. Probab. \textbf{25} (2020), paper no.~20, 1--22.
\href{https://doi.org/10.1214/20-EJP416}{doi:10.1214/20-EJP416};
\href{https://arxiv.org/abs/1512.01490}{arXiv:1512.01490v4}.

\bibitem{Kollross}
A.~Kollross, \emph{A classification of hyperpolar and cohomogeneity
one actions}, Trans. Amer. Math. Soc. \textbf{354} (2002), 571--612.
\href{https://doi.org/10.1090/S0002-9947-01-02803-3}{doi:10.1090/S0002-9947-01-02803-3}.

\bibitem{LP}
D.~Langharst and E.~Putterman, \emph{Weighted Berwald's inequality},
Indiana Univ. Math. J. \textbf{74} (2025), 47--90.
\href{https://doi.org/10.1512/iumj.2025.74.60124}{doi:10.1512/iumj.2025.74.60124}.

\bibitem{MSY}
E.~Milman, S.~Shabelman and A.~Yehudayoff,
\emph{Fixed and periodic points of the intersection body operator},
Invent. Math. \textbf{241} (2025), 509--558.
\href{https://doi.org/10.1007/s00222-025-01342-z}{doi:10.1007/s00222-025-01342-z}.

\bibitem{PettyPlane}
C.~M.~Petty, \emph{On the geometry of the Minkowski plane},
Riv. Mat. Univ. Parma \textbf{6} (1955), 269--292.

\bibitem{Petty}
C.~M.~Petty, \emph{Centroid surfaces},
Pacific J. Math. \textbf{11} (1961), 1535--1547.
\url{https://msp.org/pjm/1961/11-4/pjm-v11-n4-p34-s.pdf}.

\bibitem{Reuter}
C.~Reuter, \emph{Local fixed point results for centroid body operators},
\href{https://arxiv.org/abs/2312.10574}{arXiv:2312.10574v2}, 2024.

\bibitem{Schneider}
R.~Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory},
expanded second edition, Encyclopedia of Mathematics and its
Applications \textbf{151}, Cambridge University Press, 2014.
\end{thebibliography}
\end{document}